\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs,array,capt-of}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,positioning,calc,decorations.markings}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\usepackage{enumitem}
\usepackage{xurl}
\hypersetup{pdftitle={The Alon-Tarsi (1992) conjecture: for n>2, congruences modulo divisors of (n!)\string^3 can prove it
only at Drisko's orders}, pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\cyc}{\operatorname{cyc}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathbb F}

\title[The Alon--Tarsi (1992) conjecture and congruences modulo divisors of $(n!)^3$]{The Alon--Tarsi (1992)
conjecture: for $n>2$, congruences modulo divisors of $(n!)^3$ can prove it only at Drisko's orders}
\author{Dave Goel}
\subjclass[2020]{Primary 05B15; Secondary 05C45, 11A07, 20D20}
\keywords{Latin squares, Alon--Tarsi conjecture, even and odd Latin squares, circuit partition polynomial, Sylow
subgroups, congruences}
\newif\ifdraftstamp \draftstampfalse

\date{}
\dedicatory{\upshape\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.24575579}{November 26, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/MBKBZ.QKQVI}{mathpreprints.org/MBKBZ.QKQVI}}

\dimen\footins=9.2in
\begin{document}

\begin{abstract}
A Latin square of even order is even or odd according to the product of the signs of its rows and columns, read as
permutations. The Alon--Tarsi conjecture (1992) says that for every even $n$ the numbers $L^e_n$ and $L^o_n$ of even and
odd Latin squares of order $n$ are different. Drisko proved it for $n=p+1$, $p$ an odd prime (Drisko's orders), by showing that
$p^3$ does not divide $L^e_n-L^o_n$; here $p^3$ divides $(n!)^3$, the order of the group that renames the rows, the
columns and the symbols. Stones and Wanless observed that a congruence modulo a divisor of $(n!)^3$ can prove the conjecture at order
$n$ only through a prime factor of $c_n=(n!)^3/\gcd\bigl(L^e_n-L^o_n,(n!)^3\bigr)$. They found $c_n$ for $n\le9$, and
their results show that no prime $q$ with $n/2<q<n-1$ divides it. We determine $c_n$ for every even $n\ge8$: $c_n=n-1$ if $n-1$ is
prime, and $c_n=1$ otherwise. So, for $n>2$, such congruences can prove the conjecture at Drisko's orders and only there, and the smallest open
order, $26$, needs a different method. The main tool is an exact identity expressing $L^e_n-L^o_n$, up to sign, as $(n-1)!$
times a circuit-partition-polynomial value for the complete directed graph with two loops at each vertex.
Successive vertex removals give a quadratic lower bound for the exponent of each fixed prime.
A separate signed count of fixed Latin squares handles $q=n/2$.\hspace{0.2em}\footnotemark[2]
\end{abstract}

\maketitle
\thispagestyle{empty}
\interfootnotelinepenalty=10000
\skip\footins=7pt plus 6pt minus 3pt
\enlargethispage{44pt}
\vspace{-14pt}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_alon-tarsi-1992-congruences/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-11-27, 03:16 UTC} --- v1.60: \href{https://doi.org/10.5281/zenodo.24575579}{doi:10.5281/zenodo.24575579} (latest \href{https://doi.org/10.5281/zenodo.24575578}{24575578}) $\cdot$ \href{https://github.com/david44hello/paper_alon-tarsi-1992-congruences/tree/v1.60}{GitHub v1.60} $\cdot$ \href{https://hexagonmath.org/2611.01164}{Hexagon 2611.01164}
\item \textbf{2026-12-20, 20:32 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25461864}{doi:10.5281/zenodo.25461864} $\cdot$ \href{https://github.com/david44hello/paper_alon-tarsi-1992-congruences/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 03:36 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25550728}{doi:10.5281/zenodo.25550728} $\cdot$ \href{https://github.com/david44hello/paper_alon-tarsi-1992-congruences/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_alon-tarsi-1992-congruences/tree/v1.60/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-11-29-000004} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-29-000004&version=1} registers 3 selected statements, covering Theorems~A, B, and~C, on tag \url{https://github.com/david44hello/paper_alon-tarsi-1992-congruences/tree/v1.61/lean} ). All 43 checked statements (Theorems~A, B, and~C, Theorems~4.1, 5.5, and~6.1, Corollaries~3.4 and~4.2, Propositions~3.5--3.6, 6.9, and~6.12, the lemmas of~Sections~3, 5, and~6, Remark~5.2, the in-text identities and small-order bounds, and the cited theorems of Drisko and of Stones and Wanless) are proved unconditionally using only Lean's three standard axioms.}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

A \emph{Latin square} of order $n$ is an $n\times n$ array filled with the symbols $1,\dots,n$ so that every symbol
occurs exactly once in each row and exactly once in each column. Read from left to right, each row is a permutation of the
symbols, and read from top to bottom, so is each column. A Latin square is \emph{even} if the product of the signs of
these $2n$ permutations is $+1$, and \emph{odd} if it is $-1$ (Figure~\ref{fig:evenodd}). Let $L^e_n$ and $L^o_n$ be the
numbers of even and odd Latin squares of order $n$. For odd $n>1$ these numbers are equal: exchanging the first two rows
of a square leaves the set of row permutations unchanged and composes every column permutation with a transposition, so
it changes the sign of the square by $(-1)^n=-1$ and pairs the even squares with the odd ones. For even $n$ no such
pairing is known, and Alon and Tarsi conjectured that none exists.

\medskip
\noindent\textbf{The Alon--Tarsi conjecture} (1992 \cite{AT92}). \emph{For every even $n$, $L^e_n\ne L^o_n$.}

\begin{table}[t]
\caption{The best results before this paper and the new results.
Here $D_n$ is the number of even minus odd Latin squares whose first row and first column are $1,\dots,n$.
For a prime $q$, $v_q(x)$ is its exponent in a nonzero integer $x$, with $v_q(0)=\infty$.}\label{tab:results}
\vspace{-4pt}
\begin{center}
\footnotesize
\begin{tabular}{>{\raggedright\arraybackslash}p{0.46\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}}
\toprule
Best result before this paper & New result\\
\midrule
$c_n$ for $n\le9$ \cite[Section~5]{SW12} and $n=10$ (from \cite{Ber12}); for all even $n$: $n-1\mid c_n$ when $n-1$ is
prime \cite{Dri97}, and no prime $q$ with $n/2<q<n-1$ divides $c_n$ \cite[Theorem~3.5]{SW12}. &
$c_n$ for every even $n\ge8$: $c_n=n-1$ if $n-1$ is prime, and $c_n=1$ otherwise (Theorem~\ref{thm:A}).\\[3pt]
$q^{v_q((n/2)!)}\mid D_n$, from $(n/2)!\mid D_n$ \cite[Theorem~2.14]{Ber12}; one more factor $q$ for some $n$ and $q$
\cite[Theorem~3.4 and Table~4]{SW12}; $q\mid D_n$ for every prime $q\le n-2$ \cite[Theorem~3.5]{SW12}. &
$M_q(n)=q^{v_q(n!)+v_q(n)}$ divides $D_n$ for every even $n\ge8$ and every prime $q\le n-2$ (Theorem~\ref{thm:B}).\\[3pt]
Linear in $n$: $v_q(L^e_n-L^o_n)\ge v_q(n!\,(n-1)!)+v_q((n/2)!)$ \cite[Theorem~2.14]{Ber12}, plus $1$ in the cases
above \cite{SW12}; $2^{10}\mid D_{26}$ \cite[Theorem~3.2]{SW12}. &
A lower bound for $v_q(L^e_n-L^o_n)$ that is quadratic in $n$ for every fixed prime $q$; for $q=2$ it is at least
$v_2((n-1)!)+n^2/4$ (Theorem~\ref{thm:C}). At $n=26$ the exact bound gives $2^{181}\mid D_{26}$.\\
\bottomrule
\end{tabular}
\end{center}
\end{table}

\medskip
For more than three decades the Alon--Tarsi conjecture has stood among the central open problems in combinatorics; it carries the highest importance rating in the Open Problem Garden~\cite{OPG}. Alon and Tarsi showed that it implies Dinitz's conjecture on list colorings of the $n\times n$ array for even $n$ (Galvin later proved Dinitz's conjecture by other means~\cite{Gal95}, a proof featured in Aigner and Ziegler's \emph{Proofs from THE BOOK}~\cite[Chapter~38]{AZ18}). Huang and Rota~\cite{HR94} showed that the Alon--Tarsi conjecture implies Rota's basis conjecture (1989) in even dimension over characteristic~$0$ (the subject of the collaborative Polymath~12 project~\cite{Poly12} and active recent work~\cite{Sau24}). Beyond combinatorics, Kumar and Landsberg~\cite{KL15} linked the conjecture to a case of the Hadamard--Howe conjecture and to non-vanishing $\mathrm{SU}(n)$ integrals in geometric complexity theory, while B\"urgisser and Ikenmeyer~\cite{BI17} and Amanov and Yeliussizov~\cite{AY23} connected it to fundamental invariants of tensors and rectangular Kronecker coefficients.

Despite this attention, the conjecture is known only for two infinite families of even orders: when $n-1$ is prime, by Drisko~\cite{Dri97}, and when $n+1$ is prime, by Glynn~\cite{Gly10}. These two results cover every even order below $26$, so $26$ is the smallest open order. (A proof for $n=2^rp$~\cite{Dri98} rests on a result of Zappa that Glynn found to be unreliable~\cite{Gly10}. That case therefore remains open~\cite[p.~7]{SW12}.)

Drisko's proof, a congruence, is the starting point of this paper. Renaming the rows, the columns and the
symbols of a Latin square gives another Latin square. These renamings form the \emph{isotopy group} $S_n^3$, of order
$(n!)^3$. For even $n$ they do not change the sign of a square. Put $\Delta_n=L^e_n-L^o_n$. When a group $G$ whose order
is a power of a prime $q$ acts on the Latin squares by isotopies, the squares fall into orbits, and the squares in one
orbit have the same sign. A free orbit has $|G|$ squares of the same sign and contributes $\pm|G|$ to $\Delta_n$, so
\begin{equation}\label{eq:orbit}
\Delta_n\equiv\bigl(\text{signed number of squares in the smaller orbits}\bigr)\pmod{|G|}.
\end{equation}
The squares on the right are fixed by some element of $G$ other than the identity. Their nontrivial symmetries make
the smaller-orbit contributions accessible to counting in the cases below. For $n=p+1$, $p$ an odd prime, Drisko took for $G$ a Sylow $p$-subgroup of $S_n^3$, of
order $p^3$, counted these squares and found $\Delta_n\equiv\pm p^2\pmod{p^3}$. This shows $L^e_n\ne L^o_n$. We call the orders $n=p+1$, $p$ an odd prime,
\emph{Drisko's orders}. (Glynn's
congruence for $n=p-1$ is modulo $p=n+1$. It is not of this kind, because $p$ does not divide $(n!)^3$.)

Can such a congruence decide the conjecture at other orders? Stones and Wanless examined this
question in their paper ``How not to prove the Alon--Tarsi conjecture'' \cite{SW12}. A congruence modulo a divisor
$m$ of $(n!)^3$ can show $\Delta_n\ne0$ only if $m$ does not divide $\Delta_n$, and then some prime divides $m$ to a
higher power than it divides $\Delta_n$. So the primes that can be used are those dividing
\[
c_n=\frac{(n!)^3}{\gcd\bigl(\Delta_n,(n!)^3\bigr)}\qquad(n\text{ even}).
\]
In particular, if $c_n=1$, then $(n!)^3$ divides $\Delta_n$, every congruence modulo a divisor of $(n!)^3$ reads
$\Delta_n\equiv0$, and no such congruence can prove the conjecture at order $n$. This is compatible with both
$\Delta_n=0$ and a nonzero multiple of $(n!)^3$. (Stones and Wanless write $b_n$ for this
number and $c_n$ for an equal one defined through reduced squares; see \eqref{eq:cn-reduced}.) They found $c_n$ for
$n\le9$. At the even orders, $c_2=4$, $c_4=24$, $c_6=15$ and $c_8=7$. Their theorem \cite[Theorem~3.5]{SW12} also implies that no prime $q$ with
$n/2<q<n-1$ divides $c_n$, and Drisko's congruence shows that $p=n-1$ divides $c_n$ whenever it is
prime. Berndsen's computation of the case $n=10$ \cite[Table~2.2]{Ber12} gives $c_{10}=1$. Our main result determines $c_n$
for every even $n\ge8$.

\begin{samepage}
\begin{mainthm}\label{thm:A}
For every even $n\ge8$,
\[
c_n=\begin{cases} n-1 & \text{if $n-1$ is prime},\\ 1 & \text{otherwise}.\end{cases}
\]
Equivalently, $(n!)^3$ divides $L^e_n-L^o_n$ when $n-1$ is not prime, and $(n!)^3/(n-1)$, but not $(n!)^3$, divides it
when $n-1$ is prime.
\end{mainthm}
\end{samepage}

The orders $4$ and $6$ are Drisko's orders: $c_4=24$ is divisible by $3$, and $c_6=15$ by $5$. So, for every even $n>2$, a
congruence modulo a divisor of $(n!)^3$ can prove the Alon--Tarsi conjecture at order $n$ exactly when $n-1$ is prime
(Figure~\ref{fig:summary}).

We prove Theorem~\ref{thm:A} one prime at a time. For a prime $q$ let $v_q(x)$ be the exponent of $q$ in a nonzero
integer $x$, with $v_q(0)=\infty$. By the definition of $c_n$, $q\nmid c_n$ means that $q^{3v_q(n!)}$, the full power of $q$ in $(n!)^3$,
divides $\Delta_n$. It is convenient to divide out a known factor: let $D_n$ be the number of even minus the number of
odd \emph{reduced} Latin squares of order $n$, those whose first row and first column are $1,2,\dots,n$ in this order.
For even $n$, $\Delta_n=n!\,(n-1)!\,D_n$ (see \eqref{eq:normal}), so $q\nmid c_n$ exactly when $D_n$ is divisible by
\[
M_q(n)=q^{\,v_q(n!)+v_q(n)},
\]
which we call the \emph{natural modulus} of $D_n$ at the prime $q$. A Sylow
$q$-subgroup $G$ of $S_n^3$ has order $q^{3v_q(n!)}$, so \eqref{eq:orbit} determines $\Delta_n$ only modulo $q^{3v_q(n!)}$.
After normalization, this is precisely the residue of $D_n$ modulo $M_q(n)$.
Thus, for congruences modulo divisors of $(n!)^3$, the available $q$-adic information about $D_n$ is its residue modulo $M_q(n)$.
Table~\ref{tab:results}
compares our three theorems with what was known before.

\begin{figure}[t]
\begin{tikzpicture}
\node[font=\small] at (1.650,0.35) {an even square};
\draw[draw=black] (0.000,0.000) rectangle ++(0.55,-0.55);
\node at (0.275,-0.275) {1};
\draw[draw=black] (0.550,0.000) rectangle ++(0.55,-0.55);
\node at (0.825,-0.275) {2};
\draw[draw=black] (1.100,0.000) rectangle ++(0.55,-0.55);
\node at (1.375,-0.275) {3};
\draw[draw=black] (1.650,0.000) rectangle ++(0.55,-0.55);
\node at (1.925,-0.275) {4};
\draw[draw=black] (2.200,0.000) rectangle ++(0.55,-0.55);
\node at (2.475,-0.275) {5};
\draw[draw=black] (2.750,0.000) rectangle ++(0.55,-0.55);
\node at (3.025,-0.275) {6};
\draw[draw=black] (0.000,-0.550) rectangle ++(0.55,-0.55);
\node at (0.275,-0.825) {2};
\draw[draw=black] (0.550,-0.550) rectangle ++(0.55,-0.55);
\node at (0.825,-0.825) {3};
\draw[draw=black] (1.100,-0.550) rectangle ++(0.55,-0.55);
\node at (1.375,-0.825) {4};
\draw[draw=black] (1.650,-0.550) rectangle ++(0.55,-0.55);
\node at (1.925,-0.825) {5};
\draw[draw=black] (2.200,-0.550) rectangle ++(0.55,-0.55);
\node at (2.475,-0.825) {6};
\draw[draw=black] (2.750,-0.550) rectangle ++(0.55,-0.55);
\node at (3.025,-0.825) {1};
\draw[draw=black] (0.000,-1.100) rectangle ++(0.55,-0.55);
\node at (0.275,-1.375) {3};
\draw[draw=black] (0.550,-1.100) rectangle ++(0.55,-0.55);
\node at (0.825,-1.375) {4};
\draw[draw=black] (1.100,-1.100) rectangle ++(0.55,-0.55);
\node at (1.375,-1.375) {5};
\draw[draw=black] (1.650,-1.100) rectangle ++(0.55,-0.55);
\node at (1.925,-1.375) {6};
\draw[draw=black] (2.200,-1.100) rectangle ++(0.55,-0.55);
\node at (2.475,-1.375) {1};
\draw[draw=black] (2.750,-1.100) rectangle ++(0.55,-0.55);
\node at (3.025,-1.375) {2};
\draw[draw=black] (0.000,-1.650) rectangle ++(0.55,-0.55);
\node at (0.275,-1.925) {4};
\draw[draw=black] (0.550,-1.650) rectangle ++(0.55,-0.55);
\node at (0.825,-1.925) {5};
\draw[draw=black] (1.100,-1.650) rectangle ++(0.55,-0.55);
\node at (1.375,-1.925) {6};
\draw[draw=black] (1.650,-1.650) rectangle ++(0.55,-0.55);
\node at (1.925,-1.925) {1};
\draw[draw=black] (2.200,-1.650) rectangle ++(0.55,-0.55);
\node at (2.475,-1.925) {2};
\draw[draw=black] (2.750,-1.650) rectangle ++(0.55,-0.55);
\node at (3.025,-1.925) {3};
\draw[draw=black] (0.000,-2.200) rectangle ++(0.55,-0.55);
\node at (0.275,-2.475) {5};
\draw[draw=black] (0.550,-2.200) rectangle ++(0.55,-0.55);
\node at (0.825,-2.475) {6};
\draw[draw=black] (1.100,-2.200) rectangle ++(0.55,-0.55);
\node at (1.375,-2.475) {1};
\draw[draw=black] (1.650,-2.200) rectangle ++(0.55,-0.55);
\node at (1.925,-2.475) {2};
\draw[draw=black] (2.200,-2.200) rectangle ++(0.55,-0.55);
\node at (2.475,-2.475) {3};
\draw[draw=black] (2.750,-2.200) rectangle ++(0.55,-0.55);
\node at (3.025,-2.475) {4};
\draw[draw=black] (0.000,-2.750) rectangle ++(0.55,-0.55);
\node at (0.275,-3.025) {6};
\draw[draw=black] (0.550,-2.750) rectangle ++(0.55,-0.55);
\node at (0.825,-3.025) {1};
\draw[draw=black] (1.100,-2.750) rectangle ++(0.55,-0.55);
\node at (1.375,-3.025) {2};
\draw[draw=black] (1.650,-2.750) rectangle ++(0.55,-0.55);
\node at (1.925,-3.025) {3};
\draw[draw=black] (2.200,-2.750) rectangle ++(0.55,-0.55);
\node at (2.475,-3.025) {4};
\draw[draw=black] (2.750,-2.750) rectangle ++(0.55,-0.55);
\node at (3.025,-3.025) {5};
\node[font=\small] at (3.620,-0.275) {$+$};
\node[font=\small] at (3.620,-0.825) {$-$};
\node[font=\small] at (3.620,-1.375) {$+$};
\node[font=\small] at (3.620,-1.925) {$-$};
\node[font=\small] at (3.620,-2.475) {$+$};
\node[font=\small] at (3.620,-3.025) {$-$};
\node[font=\small] at (0.275,-3.600) {$+$};
\node[font=\small] at (0.825,-3.600) {$-$};
\node[font=\small] at (1.375,-3.600) {$+$};
\node[font=\small] at (1.925,-3.600) {$-$};
\node[font=\small] at (2.475,-3.600) {$+$};
\node[font=\small] at (3.025,-3.600) {$-$};
\node[font=\footnotesize, align=center] at (1.650,-4.650) {product of row signs: $-$\\ product of column signs: $-$\\ the square is even};
\end{tikzpicture}
\hspace{3em}
\begin{tikzpicture}
\node[font=\small] at (1.650,0.35) {an odd square};
\draw[draw=black, fill=blue!18] (0.000,0.000) rectangle ++(0.55,-0.55);
\node at (0.275,-0.275) {3};
\draw[draw=black] (0.550,0.000) rectangle ++(0.55,-0.55);
\node at (0.825,-0.275) {2};
\draw[draw=black, fill=blue!18] (1.100,0.000) rectangle ++(0.55,-0.55);
\node at (1.375,-0.275) {1};
\draw[draw=black] (1.650,0.000) rectangle ++(0.55,-0.55);
\node at (1.925,-0.275) {4};
\draw[draw=black] (2.200,0.000) rectangle ++(0.55,-0.55);
\node at (2.475,-0.275) {5};
\draw[draw=black] (2.750,0.000) rectangle ++(0.55,-0.55);
\node at (3.025,-0.275) {6};
\draw[draw=black] (0.000,-0.550) rectangle ++(0.55,-0.55);
\node at (0.275,-0.825) {2};
\draw[draw=black] (0.550,-0.550) rectangle ++(0.55,-0.55);
\node at (0.825,-0.825) {3};
\draw[draw=black] (1.100,-0.550) rectangle ++(0.55,-0.55);
\node at (1.375,-0.825) {4};
\draw[draw=black] (1.650,-0.550) rectangle ++(0.55,-0.55);
\node at (1.925,-0.825) {5};
\draw[draw=black] (2.200,-0.550) rectangle ++(0.55,-0.55);
\node at (2.475,-0.825) {6};
\draw[draw=black] (2.750,-0.550) rectangle ++(0.55,-0.55);
\node at (3.025,-0.825) {1};
\draw[draw=black, fill=blue!18] (0.000,-1.100) rectangle ++(0.55,-0.55);
\node at (0.275,-1.375) {5};
\draw[draw=black] (0.550,-1.100) rectangle ++(0.55,-0.55);
\node at (0.825,-1.375) {4};
\draw[draw=black, fill=blue!18] (1.100,-1.100) rectangle ++(0.55,-0.55);
\node at (1.375,-1.375) {3};
\draw[draw=black] (1.650,-1.100) rectangle ++(0.55,-0.55);
\node at (1.925,-1.375) {6};
\draw[draw=black] (2.200,-1.100) rectangle ++(0.55,-0.55);
\node at (2.475,-1.375) {1};
\draw[draw=black] (2.750,-1.100) rectangle ++(0.55,-0.55);
\node at (3.025,-1.375) {2};
\draw[draw=black] (0.000,-1.650) rectangle ++(0.55,-0.55);
\node at (0.275,-1.925) {4};
\draw[draw=black] (0.550,-1.650) rectangle ++(0.55,-0.55);
\node at (0.825,-1.925) {5};
\draw[draw=black] (1.100,-1.650) rectangle ++(0.55,-0.55);
\node at (1.375,-1.925) {6};
\draw[draw=black] (1.650,-1.650) rectangle ++(0.55,-0.55);
\node at (1.925,-1.925) {1};
\draw[draw=black] (2.200,-1.650) rectangle ++(0.55,-0.55);
\node at (2.475,-1.925) {2};
\draw[draw=black] (2.750,-1.650) rectangle ++(0.55,-0.55);
\node at (3.025,-1.925) {3};
\draw[draw=black, fill=blue!18] (0.000,-2.200) rectangle ++(0.55,-0.55);
\node at (0.275,-2.475) {1};
\draw[draw=black] (0.550,-2.200) rectangle ++(0.55,-0.55);
\node at (0.825,-2.475) {6};
\draw[draw=black, fill=blue!18] (1.100,-2.200) rectangle ++(0.55,-0.55);
\node at (1.375,-2.475) {5};
\draw[draw=black] (1.650,-2.200) rectangle ++(0.55,-0.55);
\node at (1.925,-2.475) {2};
\draw[draw=black] (2.200,-2.200) rectangle ++(0.55,-0.55);
\node at (2.475,-2.475) {3};
\draw[draw=black] (2.750,-2.200) rectangle ++(0.55,-0.55);
\node at (3.025,-2.475) {4};
\draw[draw=black] (0.000,-2.750) rectangle ++(0.55,-0.55);
\node at (0.275,-3.025) {6};
\draw[draw=black] (0.550,-2.750) rectangle ++(0.55,-0.55);
\node at (0.825,-3.025) {1};
\draw[draw=black] (1.100,-2.750) rectangle ++(0.55,-0.55);
\node at (1.375,-3.025) {2};
\draw[draw=black] (1.650,-2.750) rectangle ++(0.55,-0.55);
\node at (1.925,-3.025) {3};
\draw[draw=black] (2.200,-2.750) rectangle ++(0.55,-0.55);
\node at (2.475,-3.025) {4};
\draw[draw=black] (2.750,-2.750) rectangle ++(0.55,-0.55);
\node at (3.025,-3.025) {5};
\node[font=\small] at (3.620,-0.275) {$-$};
\node[font=\small] at (3.620,-0.825) {$-$};
\node[font=\small] at (3.620,-1.375) {$-$};
\node[font=\small] at (3.620,-1.925) {$-$};
\node[font=\small] at (3.620,-2.475) {$-$};
\node[font=\small] at (3.620,-3.025) {$-$};
\node[font=\small] at (0.275,-3.600) {$+$};
\node[font=\small] at (0.825,-3.600) {$-$};
\node[font=\small] at (1.375,-3.600) {$+$};
\node[font=\small] at (1.925,-3.600) {$-$};
\node[font=\small] at (2.475,-3.600) {$+$};
\node[font=\small] at (3.025,-3.600) {$-$};
\node[font=\footnotesize, align=center] at (1.650,-4.650) {product of row signs: $+$\\ product of column signs: $-$\\ the square is odd};
\end{tikzpicture}
\caption{An even and an odd Latin square of order $6$, with the sign of each row and each column ($6$ is the smallest
even order with an odd square: every square of order $2$ or $4$ is even). The right square is the left one with two entries exchanged in each row that has blue shaded cells.
The three row transpositions contribute $-1$, whereas the two column $3$-cycles contribute $+1$; hence the sign of the square changes.}
\label{fig:evenodd}
\end{figure}

\begin{figure}[t]
\begin{tikzpicture}
\begin{axis}[width=0.5\textwidth, height=0.34\textwidth, xmin=0, xmax=42, ymin=0, ymax=54,
  xlabel={order $n$}, ylabel={$c_n$}, ylabel style={rotate=-90}, xlabel style={yshift=1.2ex},
  xtick={2,10,20,26,30,40}, xticklabels={2,10,20,\textbf{26},30,40}, ytick={0,10,20,30,40}, tick label style={font=\footnotesize},
  axis on top, clip=false,
  title={\small known before this paper}]
\fill[fill=green!55!black!35, draw=black] (axis cs:1.28,0) rectangle (axis cs:2.7199999999999998,4);
\fill[fill=green!55!black!35, draw=black] (axis cs:3.2800000000000002,0) rectangle (axis cs:4.72,24);
\fill[fill=green!55!black!35, draw=black] (axis cs:5.28,0) rectangle (axis cs:6.72,15);
\fill[fill=green!55!black!35, draw=black] (axis cs:7.28,0) rectangle (axis cs:8.72,7);
\fill[fill=red!55!white, draw=black] (axis cs:9.28,0) rectangle (axis cs:10.72,1);
\fill[fill=green!55!black!35, draw=black] (axis cs:11.28,0) rectangle (axis cs:12.72,11);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:11.28,11) rectangle (axis cs:12.72,54);
\fill[fill=green!55!black!35, draw=black] (axis cs:13.28,0) rectangle (axis cs:14.72,13);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:13.28,13) rectangle (axis cs:14.72,54);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:15.28,0) rectangle (axis cs:16.72,54);
\fill[fill=green!55!black!35, draw=black] (axis cs:17.28,0) rectangle (axis cs:18.72,17);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:17.28,17) rectangle (axis cs:18.72,54);
\fill[fill=green!55!black!35, draw=black] (axis cs:19.28,0) rectangle (axis cs:20.72,19);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:19.28,19) rectangle (axis cs:20.72,54);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:21.28,0) rectangle (axis cs:22.72,54);
\fill[fill=green!55!black!35, draw=black] (axis cs:23.28,0) rectangle (axis cs:24.72,23);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:23.28,23) rectangle (axis cs:24.72,54);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:25.28,0) rectangle (axis cs:26.72,54);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:27.28,0) rectangle (axis cs:28.72,54);
\fill[fill=green!55!black!35, draw=black] (axis cs:29.28,0) rectangle (axis cs:30.72,29);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:29.28,29) rectangle (axis cs:30.72,54);
\fill[fill=green!55!black!35, draw=black] (axis cs:31.28,0) rectangle (axis cs:32.72,31);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:31.28,31) rectangle (axis cs:32.72,54);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:33.28,0) rectangle (axis cs:34.72,54);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:35.28,0) rectangle (axis cs:36.72,54);
\fill[fill=green!55!black!35, draw=black] (axis cs:37.28,0) rectangle (axis cs:38.72,37);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:37.28,37) rectangle (axis cs:38.72,54);
\fill[pattern=north east lines, pattern color=black!55, draw=black!55] (axis cs:39.28,0) rectangle (axis cs:40.72,54);
\node[fill=white, inner sep=1.5pt, font=\footnotesize] at (axis cs:26,49) {$c_n$ not determined};
\node[font=\scriptsize] at (axis cs:6,27.5) {computed};
\draw[thin] (axis cs:1,26) -- (axis cs:11,26);
\node[font=\scriptsize] at (axis cs:10,2.1) {1};
\end{axis}
\end{tikzpicture}
\hfill
\begin{tikzpicture}
\begin{axis}[width=0.5\textwidth, height=0.34\textwidth, xmin=0, xmax=42, ymin=0, ymax=54,
  xlabel={order $n$}, ylabel={$c_n$}, ylabel style={rotate=-90}, xlabel style={yshift=1.2ex},
  xtick={2,10,20,26,30,40}, xticklabels={2,10,20,\textbf{26},30,40}, ytick={0,10,20,30,40}, tick label style={font=\footnotesize},
  axis on top, clip=false,
  title={\small this paper (Theorem~A)}]
\fill[fill=green!55!black!15, draw=black!60, densely dashed] (axis cs:1.28,0) rectangle (axis cs:2.7199999999999998,4);
\fill[fill=green!55!black!15, draw=black!60, densely dashed] (axis cs:3.2800000000000002,0) rectangle (axis cs:4.72,24);
\fill[fill=green!55!black!15, draw=black!60, densely dashed] (axis cs:5.28,0) rectangle (axis cs:6.72,15);
\fill[fill=green!55!black!35, draw=black] (axis cs:7.28,0) rectangle (axis cs:8.72,7);
\fill[fill=red!55!white, draw=black] (axis cs:9.28,0) rectangle (axis cs:10.72,1);
\fill[fill=green!55!black!35, draw=black] (axis cs:11.28,0) rectangle (axis cs:12.72,11);
\fill[fill=green!55!black!35, draw=black] (axis cs:13.28,0) rectangle (axis cs:14.72,13);
\fill[fill=red!55!white, draw=black] (axis cs:15.28,0) rectangle (axis cs:16.72,1);
\fill[fill=green!55!black!35, draw=black] (axis cs:17.28,0) rectangle (axis cs:18.72,17);
\fill[fill=green!55!black!35, draw=black] (axis cs:19.28,0) rectangle (axis cs:20.72,19);
\fill[fill=red!55!white, draw=black] (axis cs:21.28,0) rectangle (axis cs:22.72,1);
\fill[fill=green!55!black!35, draw=black] (axis cs:23.28,0) rectangle (axis cs:24.72,23);
\fill[fill=red!55!white, draw=black] (axis cs:25.28,0) rectangle (axis cs:26.72,1);
\fill[fill=red!55!white, draw=black] (axis cs:27.28,0) rectangle (axis cs:28.72,1);
\fill[fill=green!55!black!35, draw=black] (axis cs:29.28,0) rectangle (axis cs:30.72,29);
\fill[fill=green!55!black!35, draw=black] (axis cs:31.28,0) rectangle (axis cs:32.72,31);
\fill[fill=red!55!white, draw=black] (axis cs:33.28,0) rectangle (axis cs:34.72,1);
\fill[fill=red!55!white, draw=black] (axis cs:35.28,0) rectangle (axis cs:36.72,1);
\fill[fill=green!55!black!35, draw=black] (axis cs:37.28,0) rectangle (axis cs:38.72,37);
\fill[fill=red!55!white, draw=black] (axis cs:39.28,0) rectangle (axis cs:40.72,1);
\node[fill=white, inner sep=1.5pt, font=\footnotesize, align=center, anchor=north] at (axis cs:23,53) {For even $n\ge8$:\\ $c_n=n-1$ if $n-1$ is prime,\\ $c_n=1$ otherwise};
\node[font=\scriptsize] at (axis cs:7.2,27.5) {computed \cite{SW12}};
\node[font=\scriptsize] at (axis cs:26,2.1) {1};
\node[font=\scriptsize] at (axis cs:10,2.1) {1};
\node[font=\scriptsize] at (axis cs:16,2.1) {1};
\node[font=\scriptsize] at (axis cs:22,2.1) {1};
\node[font=\scriptsize] at (axis cs:28,2.1) {1};
\node[font=\scriptsize] at (axis cs:34,2.1) {1};
\node[font=\scriptsize] at (axis cs:36,2.1) {1};
\node[font=\scriptsize] at (axis cs:40,2.1) {1};
\end{axis}
\end{tikzpicture}
\caption{Green marks a known usable prime for the specified congruence method; red marks its failure; grey hatching
marks an undetermined value of $c_n$. Here $c_n=(n!)^3/\gcd(\Delta_n,(n!)^3)$ for even $n\le40$;
$c_n=1$ blocks congruences modulo divisors of $(n!)^3$, not the Alon--Tarsi conjecture.
Left: the computed values through $n=10$, and the known divisor $n-1$ at Drisko's orders.
Right: Theorem A gives $c_n=n-1$ at Drisko's orders and $c_n=1$ otherwise, for even $n\ge8$;
the pale dashed bars at $n=2,4,6$ are the computed values of Stones and Wanless.
The smallest open order, $26$, is marked in bold in both panels; $c_{26}=1$.}
\label{fig:summary}
\end{figure}

For even $n\ge8$, our second theorem gives divisibility by the natural modulus at every prime $q\le n-2$.

\begin{mainthm}\label{thm:B}
For every even $n\ge8$ and every prime $q\le n-2$, the natural modulus $M_q(n)=q^{\,v_q(n!)+v_q(n)}$ divides $D_n$.
\end{mainthm}

Every prime factor of $(n!)^3$ is at most $n-1$ when $n>2$ is even. Theorem~\ref{thm:B} therefore leaves only the prime
$p=n-1$, when it is prime. There Drisko's congruence shows that $p$ exactly divides $c_n$. This is how
Theorem~\ref{thm:A} follows (Section~\ref{sec:cn}).

For $q=2$ and the odd primes $q\le n/3$ we prove Theorem~\ref{thm:B} through an exact identity instead of a
congruence. For each fixed prime $q$, the bound we obtain, Theorem~\ref{thm:C}, grows quadratically in $n$. Let
$f_q(n,N)$ be the least value of $v_q(m_1!\cdots m_N!)$ over all ways of writing $n=m_1+\dots+m_N$ with positive
integers $m_i$.

\begin{samepage}
\begin{mainthm}\label{thm:C}
For every even $n$ and every prime $q$,
\[
v_q(L^e_n-L^o_n)\ \ge\ v_q\bigl((n-1)!\bigr)+\sum_{N=1}^{n-1}f_q(n,N).
\]
The right side is at least $v_q(n!\,(n-1)!)+a(a-1)/2$ with $a=\lfloor n/q\rfloor$, a bound that is quadratic in $n$
for every fixed $q$. For $q=2$ it is at least $v_2((n-1)!)+n^2/4$.
\end{mainthm}
\end{samepage}

For example, the exact sum in Theorem~\ref{thm:C} gives $2^{181}\mid D_{26}$ (the form $n^2/4$ alone
gives $2^{146}$). Before, only $2^{10}\mid D_{26}$ was known
\cite[Theorem~3.2]{SW12} (also from $13!\mid D_{26}$ \cite[Theorem~2.14]{Ber12}), and the natural modulus is only
$M_2(26)=2^{24}$. So the $2$-part of $D_n$ lies far beyond what any congruence modulo a divisor of $(n!)^3$ can see.
Theorem~\ref{thm:C} is Theorem~\ref{thm:quadratic}(a), (b) and Corollary~\ref{cor:floor} below.

\medskip
\noindent\textbf{The ideas of the proofs.} The proof of Theorem~\ref{thm:B} splits the primes $q\le n-2$ into four
ranges, each with its own argument (Figure~\ref{fig:primes}).

\emph{The prime $2$ and the odd primes $q\le n/3$} (Section~\ref{sec:quadratic}). Here Theorem~\ref{thm:C}
implies Theorem~\ref{thm:B}. It rests on an exact identity (Section~\ref{sec:circuit}): $L^e_n-L^o_n$ is, up to
sign, $(n-1)!$ times the value at $x=-n$ of the circuit partition polynomial of the directed graph on $n-1$ vertices
with one arc from each vertex to each other vertex and two loops at each vertex. This polynomial counts the ways of
splitting the arcs into closed trails. A vertex can be removed by joining its incoming arcs to its outgoing ones
(Figure~\ref{fig:elim}). At $x=-n$ each removal writes the value as the product of the factorials of the numbers of
arcs into the removed vertex, times an integer combination of values for the smaller graphs. Removing the vertices one at a time collects one such product of
factorials per step, and their exponents of $q$ add up to the quadratic bound.

\emph{The odd primes $q$ with $n/3<q<n/2$} (Section~\ref{sec:sylow}). For $n=3q-1$ vertex removal already suffices;
for $2q<n\le3q-3$, it falls short by one factor of
$q$. We remove all vertices but $2q$ at once and group the resulting terms under the symmetric group of the remaining
$2q$ vertices: a term with a small stabilizer comes in an orbit whose size is divisible by $q$, and in a term fixed
by a $q$-cycle the $q$ walks that leave one vertex all end at one vertex $w$, so column $w$ of the smaller matrix has
an entry at least $q+1$. This gives the extra factor $q$.

\emph{The prime $q=n/2$} (Section~\ref{sec:twoq}). Here we return to
Drisko's method, with a Sylow $q$-subgroup $\F_q^6$ of $S_n^3$. A M\"obius inversion over its subgroups expresses
$\Delta_n$ modulo $q^6$ through the signed numbers of squares fixed by its subgroups of rank $1$, $2$ and $3$. Together,
the subgroups of rank two and three contribute a multiple of $q^6$. Individual rank-one contributions are divisible by $q^4$; to determine their sum modulo $q^6$ we must retain their
cancellation. The sum gives
$\Delta_{2q}\equiv q^5\sum_{m=1}^{q-1}m^{-2}\pmod{q^6}$, and $\sum_{m=1}^{q-1}m^{-2}\equiv0\pmod q$ for $q\ge5$.

\emph{The primes $q$ with $n/2<q\le n-2$.} Here $M_q(n)=q$, and $q\mid D_n$ is due to Stones and Wanless
\cite[Theorem~3.5]{SW12}.

\begin{figure}[t]
\begin{tikzpicture}[x=0.6cm, y=1cm]
\fill[blue!12] (1.500,0.35) rectangle (8.667,1.6);
\draw[black!55] (1.500,0.35) rectangle (8.667,1.6);
\node[font=\footnotesize, align=center] at (5.083,0.9750000000000001) {vertex removal\\ Theorem~\ref{thm:quadratic}(c)};
\fill[green!22!white] (8.667,0.35) rectangle (12.500,1.6);
\draw[black!55] (8.667,0.35) rectangle (12.500,1.6);
\node[font=\footnotesize, align=center] at (10.583,0.9750000000000001) {orbit\\ grouping\\ Theorem~\ref{thm:quad-P}};
\fill[black!8] (13.500,0.35) rectangle (24.500,1.6);
\draw[black!55] (13.500,0.35) rectangle (24.500,1.6);
\node[font=\footnotesize, align=center] at (19.000,0.9750000000000001) {Stones--Wanless (2012)\\ \cite[Theorem~3.5]{SW12}};
\fill[violet!35!white] (12.500,0.35) rectangle (13.500,1.6);
\draw[black!55] (12.500,0.35) rectangle (13.500,1.6);
\draw[black!55] (13,1.6) -- (13,1.85);
\node[font=\footnotesize, align=center, anchor=south] at (13.000,1.85) {$q=n/2=13$:\\ Theorem~\ref{thm:twoq}};
\draw[black!55, densely dashed] (25,0.35) -- (25,1.75);
\node[font=\footnotesize, align=center, anchor=south] at (24.4,1.75) {$n-1=25$ is not prime:\\ no prime remains for $c_{26}$};
\draw[->, thick] (0.5,0) -- (27.2,0) node[right] {$q$};
\draw[black!50] (1,-0.06) -- (1,0.06);
\draw[black!50] (2,-0.06) -- (2,0.06);
\draw[black!50] (3,-0.06) -- (3,0.06);
\draw[black!50] (4,-0.06) -- (4,0.06);
\draw[black!50] (5,-0.06) -- (5,0.06);
\draw[black!50] (6,-0.06) -- (6,0.06);
\draw[black!50] (7,-0.06) -- (7,0.06);
\draw[black!50] (8,-0.06) -- (8,0.06);
\draw[black!50] (9,-0.06) -- (9,0.06);
\draw[black!50] (10,-0.06) -- (10,0.06);
\draw[black!50] (11,-0.06) -- (11,0.06);
\draw[black!50] (12,-0.06) -- (12,0.06);
\draw[black!50] (13,-0.06) -- (13,0.06);
\draw[black!50] (14,-0.06) -- (14,0.06);
\draw[black!50] (15,-0.06) -- (15,0.06);
\draw[black!50] (16,-0.06) -- (16,0.06);
\draw[black!50] (17,-0.06) -- (17,0.06);
\draw[black!50] (18,-0.06) -- (18,0.06);
\draw[black!50] (19,-0.06) -- (19,0.06);
\draw[black!50] (20,-0.06) -- (20,0.06);
\draw[black!50] (21,-0.06) -- (21,0.06);
\draw[black!50] (22,-0.06) -- (22,0.06);
\draw[black!50] (23,-0.06) -- (23,0.06);
\draw[black!50] (24,-0.06) -- (24,0.06);
\draw[black!50] (25,-0.06) -- (25,0.06);
\draw[black!50] (26,-0.06) -- (26,0.06);
\fill (2,0) circle (2.4pt);
\node[font=\small, anchor=north] at (2,-0.12) {$2$};
\fill (3,0) circle (2.4pt);
\node[font=\small, anchor=north] at (3,-0.12) {$3$};
\fill (5,0) circle (2.4pt);
\node[font=\small, anchor=north] at (5,-0.12) {$5$};
\fill (7,0) circle (2.4pt);
\node[font=\small, anchor=north] at (7,-0.12) {$7$};
\fill (11,0) circle (2.4pt);
\node[font=\small, anchor=north] at (11,-0.12) {$11$};
\fill (13,0) circle (2.4pt);
\node[font=\small, anchor=north] at (13,-0.12) {$13$};
\fill (17,0) circle (2.4pt);
\node[font=\small, anchor=north] at (17,-0.12) {$17$};
\fill (19,0) circle (2.4pt);
\node[font=\small, anchor=north] at (19,-0.12) {$19$};
\fill (23,0) circle (2.4pt);
\node[font=\small, anchor=north] at (23,-0.12) {$23$};
\draw[black!60, densely dotted] (8.667,0) -- (8.667,0.35);
\node[font=\scriptsize, anchor=north] at (8.667,-0.55) {$n/3=26/3$};
\draw[black!60, densely dotted] (13.000,0) -- (13.000,0.35);
\node[font=\scriptsize, anchor=north] at (13.000,-0.55) {$n/2=13$};
\draw[black!60, densely dotted] (24.000,0) -- (24.000,0.35);
\node[font=\scriptsize, anchor=north] at (24.000,-0.55) {$n-2=24$};
\draw[black!60, densely dotted] (26.000,0) -- (26.000,0.35);
\node[font=\scriptsize, anchor=north] at (26.000,-0.95) {$n=26$};
\end{tikzpicture}
\caption{Shading separates the four prime ranges; the violet block highlights the case $q=n/2$. Each range names the argument that proves Theorem~\ref{thm:B} for its primes, shown here for $n=26$. All four
ranges occur at $n=26$, and the only candidate left over, $n-1=25$, is not prime. Hence $c_{26}=1$, and no congruence modulo
a divisor of $(n!)^3$ can decide the order $26$.}
\label{fig:primes}
\end{figure}

Section~\ref{sec:notation} fixes notation and recalls the known facts we use. Sections~\ref{sec:circuit}
and~\ref{sec:quadratic} prove Theorem~\ref{thm:C}, Section~\ref{sec:sylow} the case $n/3<q<n/2$, and
Section~\ref{sec:twoq} the case $q=n/2$. Section~\ref{sec:cn} assembles the proofs of Theorems~\ref{thm:A}
and~\ref{thm:B}, and Section~\ref{sec:discussion} discusses implications and open directions.

\section{Notation and known facts}\label{sec:notation}

We index rows, columns and symbols by $[n]=\{1,\dots,n\}$, and view a Latin square $L$ as a map $[n]^2\to[n]$,
$(r,c)\mapsto L(r,c)$. Its row $r$ is the permutation $\rho_r=L(r,\cdot)$, which sends a column to a symbol, and its column
$c$ is the permutation $\gamma_c=L(\cdot,c)$, which sends a row to a symbol. For a symbol $s$ let $\zeta_s$ be the
permutation that sends a row $r$ to the column $c$ with $L(r,c)=s$. Put
\[
\sgn_{\mathrm{row}}(L)=\prod_r\sgn\rho_r,\qquad \sgn_{\mathrm{col}}(L)=\prod_c\sgn\gamma_c,\qquad
\sgn_{\mathrm{sym}}(L)=\prod_s\sgn\zeta_s,
\]
and let $\eps(L)=\sgn_{\mathrm{row}}(L)\,\sgn_{\mathrm{col}}(L)$ be the \emph{sign} of $L$. Thus $L$ is even if
$\eps(L)=1$ and odd if $\eps(L)=-1$. Then
\[
\Delta_n=\sum_L\eps(L)=L^e_n-L^o_n,
\]
the sum over all Latin squares of order $n$. A Latin square is \emph{reduced} if its first row and its first column are
$1,2,\dots,n$ in this order, and $D_n$ is the sum of $\eps(L)$ over the reduced squares. As in the introduction,
$v_q(x)$ is the exponent of the prime $q$ in $x$, with $v_q(0)=\infty$.

An \emph{isotopy} is a triple $\sigma=(\sigma_1,\sigma_2,\sigma_3)\in S_n^3$ of permutations of the rows, the columns and
the symbols. It acts on Latin squares by $(\sigma L)(\sigma_1(r),\sigma_2(c))=\sigma_3(L(r,c))$. So row $\sigma_1(r)$ of
$\sigma L$ is $\sigma_3\circ\rho_r\circ\sigma_2^{-1}$, and column $\sigma_2(c)$ is $\sigma_3\circ\gamma_c\circ\sigma_1^{-1}$.
An isotopy that fixes $L$ is an \emph{autotopism} of $L$. We use three known facts.

\begin{itemize}
\item \emph{Janssen's identity} \cite[Theorem~3.2]{Jan95}, first proved by Richard Wilson \cite[p.~12]{Ber12} (see also
\cite[(1.2)]{SW12}): for every Latin square $L$ of order
$n$,
\begin{equation}\label{eq:janssen}
\sgn_{\mathrm{row}}(L)\,\sgn_{\mathrm{col}}(L)\,\sgn_{\mathrm{sym}}(L)=(-1)^{n(n-1)/2}.
\end{equation}
\item \emph{Isotopy invariance} \cite[(1.4)]{SW12}: by the formulas for the rows and columns of $\sigma L$,
$\sgn_{\mathrm{row}}(\sigma L)=\sgn_{\mathrm{row}}(L)\,(\sgn\sigma_2\sgn\sigma_3)^n$ and
$\sgn_{\mathrm{col}}(\sigma L)=\sgn_{\mathrm{col}}(L)\,(\sgn\sigma_1\sgn\sigma_3)^n$. Hence, for even $n$,
\begin{equation}\label{eq:isotopy}
\eps(\sigma L)=\eps(L)\qquad(\sigma\in S_n^3).
\end{equation}
\item \emph{Normalization} \cite[(1.5), (1.8)]{SW12}: for even $n$,
\begin{equation}\label{eq:normal}
\Delta_n=n!\,(n-1)!\,D_n .
\end{equation}
\end{itemize}

Stones and Wanless's $b_n$ \cite[Section~5]{SW12} is our $c_n$.
They also define $n!\,n/\gcd(D_n,n!\,n)$, denoted $c_n$ in \cite{SW12}.
For even $n$ the two agree: as $(n!)^3=n!\,(n-1)!\cdot n!\,n$, the normalization
\eqref{eq:normal} gives
\begin{equation}\label{eq:cn-reduced}
c_n=\frac{n!\,n}{\gcd(D_n,\,n!\,n)}=\frac{(n!)^3}{\gcd\bigl(\Delta_n,(n!)^3\bigr)} .
\end{equation}
As the exponent of a prime $q$ in $n!\,n$ is $v_q(n!)+v_q(n)$, this is the statement of the introduction: $q\nmid c_n$
exactly when the natural modulus $M_q(n)$ divides $D_n$.

\section{The circuit partition polynomial and vertex removal}\label{sec:circuit}

This section writes $L^e_n-L^o_n$ as a value of a graph polynomial (Proposition~\ref{prop:identity}) and proves the
rule that removes one vertex of the graph at a time (Lemma~\ref{lem:quad-elim}). Propositions~\ref{prop:quad-ind} and~\ref{prop:identity}
apply the rule $n-1$ times in all. Section~\ref{sec:quadratic} reads off the bounds.

A \emph{multidigraph} $H$ has a finite vertex set and a finite set of labeled arcs. Each arc goes from its tail to its
head. Loops and parallel arcs are allowed. Its matrix $M=M(H)$ has entry $M_{uv}$ equal to the number of arcs from
$u$ to $v$. We call $H$ \emph{$d$-regular} if every vertex has $d$ arcs coming in and $d$ arcs going out. A
\emph{transition system} $\pi$ of $H$ chooses at each vertex $v$ a bijection $\pi_v$ from the arcs into $v$ to the arcs
out of $v$. The map $a\mapsto\pi_{\mathrm{head}(a)}(a)$, which follows each arc by the next, is a permutation of the arcs. Its cycles are closed
trails (closed walks that use no arc twice), which together use every arc of $H$ exactly once. Let $\cyc(\pi)$ be the
number of these closed trails. The \emph{circuit partition polynomial} of $H$ is
\[
j(H;x)=\sum_\pi x^{\cyc(\pi)},
\]
the sum over all transition systems. (It is closely related to the Martin polynomial, introduced by Martin and studied by Las
Vergnas \cite{LV83}; see also \cite{Bol02}.) Let $K_n^\circ$ be the complete digraph with loops on $[n]$. It has one arc from every vertex
to every vertex, including one loop at each vertex. Thus $M(K_n^\circ)=J_n$, where $J_N$ denotes the all-ones matrix of size $N$. We write $J$ when the size is clear. We write $I$ for
the identity matrix, $X=(x_{uv})$ for a square matrix of independent indeterminates, and $[x^M]F$ for the coefficient of
the monomial $x^M=\prod_{u,v}x_{uv}^{M_{uv}}$ in a polynomial $F$. The link with Latin squares goes through the value of
$j$ at $x=-d$: the next lemma expresses it through a coefficient of $\det(X)^d$, and Lemma~\ref{lem:quad-latin} identifies that
coefficient with $\pm\Delta_n$.

\begin{lemma}\label{lem:quad-fact}
If $H$ is $d$-regular on $N$ vertices and $M=M(H)$, then
\[
 j(H;-d)=(-1)^{Nd}\Bigl(\prod_{u,v}M_{uv}!\Bigr)[x^M]\det(X)^d .
\]
\end{lemma}

\begin{proof}
We give each arc $a$ its own variable $y_a$ and let $Y=\sum_ay_aE_{\mathrm{tail}(a),\mathrm{head}(a)}$, where $E_{uv}$ is
the matrix unit. There are $Nd$ arcs. We compute the coefficient of $\prod_ay_a$ in $\det(Y)^d$ in two ways.

First, in the ring of formal power series in $t$ over $\mathbb Q[y_a]$,
\[
\det(I+tY)^d=\exp\Bigl(d\sum_{k\ge1}\frac{(-1)^{k-1}t^k}{k}\operatorname{tr}(Y^k)\Bigr).
\]
The polynomial $\det(I+tY)$ has degree at most $N$ in $t$, with leading coefficient $\det Y$. Therefore the coefficient of
$t^{Nd}$ on the left is $\det(Y)^d$. On the right, $\operatorname{tr}(Y^k)$ is the sum of $\prod_iy_{a_i}$ over the
rooted closed walks $(a_1,\dots,a_k)$ of length $k$. When we expand the exponential, the coefficient of $t^{Nd}\prod_ay_a$
becomes a sum over the partitions $\lambda$ of $Nd$. If $\lambda$ has $m_k$ parts equal to $k$, its term is
\[
\prod_k\frac{1}{m_k!}\Bigl(\frac{d(-1)^{k-1}}{k}\Bigr)^{m_k}\cdot\Bigl[\prod_ay_a\Bigr]\prod_i\operatorname{tr}(Y^{\lambda_i}).
\]
The last factor counts the ordered tuples of rooted closed walks, of lengths $\lambda_1,\lambda_2,\dots$, that together
use every arc exactly once. Each of these walks uses no arc twice and is therefore a closed trail. A closed trail of
length $k$ has exactly $k$ rootings, because a rotation that fixed it would repeat an arc. Trails of equal length can
fill their $m_k$ places in $m_k!$ orders. So the last factor is $z_\lambda W_\lambda$, where $z_\lambda=\prod_kk^{m_k}m_k!$ and
$W_\lambda$ is the number of ways to split the arcs into closed trails of lengths given by $\lambda$. The term of
$\lambda$ is therefore $(-1)^{Nd-c}d^{\,c}W_\lambda$ with $c=\sum_km_k$ the number of trails. A splitting of the arcs into
closed trails is the same thing as a permutation $a\mapsto a'$ of the arcs with $\mathrm{tail}(a')=\mathrm{head}(a)$,
that is, a transition system. Summing over $\lambda$,
\[
\Bigl[\prod_ay_a\Bigr]\det(Y)^d=\sum_\pi(-1)^{Nd-\cyc(\pi)}d^{\,\cyc(\pi)}=(-1)^{Nd}j(H;-d).
\]

Second, $\det Y=\det X$ under the substitution $x_{uv}=\sum_{a:\,u\to v}y_a$. A monomial $x^{M'}$ becomes a polynomial in
which $\prod_ay_a$ occurs only if $M'=M$. In that case its coefficient is $\prod_{u,v}M_{uv}!$. Comparing the two
computations proves the lemma.
\end{proof}

Lemma~\ref{lem:quad-fact} may be compared with the known evaluations of the circuit partition polynomial and of the
Martin polynomial at negative integers \cite{Bol02,LV83}. For $d=2$ compare Martin's theorem \cite[Theorem~26]{ABS04}, and
see also \cite{MM13}. Since parallel arcs are interchangeable, $j(H;x)$ depends only on the matrix $M=M(H)$. When $H$
is $d$-regular we write $j(M)$ for $j(H;-d)$.

\begin{lemma}\label{lem:quad-latin}
For even $n$, $j(K_n^\circ;-n)=[x^J]\det(X)^n=(-1)^{n/2}\Delta_n$.
\end{lemma}

\begin{proof}
The first equality is Lemma~\ref{lem:quad-fact} with $M=J$ and $N=d=n$ (the sign $(-1)^{n^2}$ is $1$ as $n$ is
even). For the second, we expand
$\det(X)^n=\prod_{k=1}^n\sum_{\sigma_k\in S_n}\sgn(\sigma_k)\prod_ix_{i\sigma_k(i)}$. A term contributes to the coefficient
of $x^J$, in which every variable occurs exactly once, when the graphs of $\sigma_1,\dots,\sigma_n$ partition $[n]^2$,
that is, when $L(i,\sigma_k(i))=k$ defines a Latin square $L$. Then $\sigma_k$ sends a row to the column that holds the
symbol $k$. Thus $\sigma_k=\zeta_k$, and the term is $\sgn_{\mathrm{sym}}(L)$. By Janssen's identity \eqref{eq:janssen},
$\sgn_{\mathrm{sym}}(L)=(-1)^{n(n-1)/2}\eps(L)$. Finally, $n(n-1)/2\equiv n/2\pmod 2$ for even $n$.
\end{proof}

The second equality is the classical expression of $L^e_n-L^o_n$ as a coefficient of $\det(X)^n$ (see, for example,
\cite{Alp17}). The divisibility results below use only $|j(K_n^\circ;-n)|=|\Delta_n|$.

The next lemma removes one vertex $w$. A closed trail that passes through $w$ enters along an arc into $w$, perhaps runs
around some loops at $w$, and leaves along an arc out of $w$. When we remove $w$, each such passage becomes one
\emph{virtual} arc (Figure~\ref{fig:elim}).

\begin{figure}[t]
\begin{tikzpicture}[>={Stealth[length=1.7mm]}, vtx/.style={circle, draw, fill=white, inner sep=1.5pt, font=\small},
  old/.style={->, black!50}, keep/.style={->, thick}, virt/.style={->, blue!70!black, very thick, densely dashed},
  lp/.style={min distance=8mm, looseness=1}, lab/.style={font=\scriptsize, inner sep=1pt}]
\begin{scope}
\node[vtx] (u) at (0,0) {$u$};
\node[vtx] (v) at (3,0) {$v$};
\node[vtx] (w) at (1.5,2.5) {$w$};
\draw[old] (u) to[bend left=10] (v);
\draw[old] (v) to[bend left=10] (u);
\draw[old] (u) to[lp, out=165, in=215] (u);
\draw[old] (u) to[lp, out=225, in=275] (u);
\draw[old] (v) to[lp, out=15, in=-35] (v);
\draw[old] (v) to[lp, out=-45, in=-95] (v);
\draw[keep] (u) to[bend left=16] node[lab, above left] {$a$} (w);
\draw[keep] (w) to[bend left=16] node[lab, below right, pos=0.45] {$a'$} (u);
\draw[keep] (v) to[bend right=16] node[lab, above right] {$b$} (w);
\draw[keep] (w) to[bend right=16] node[lab, below left, pos=0.45] {$b'$} (v);
\draw[keep] (w) to[lp, out=40, in=90] (w);
\draw[keep] (w) to[lp, out=90, in=140] (w);
\node[font=\footnotesize] at (1.5,-1.15) {$H$, matrix $J+I$};
\end{scope}
\draw[->, thick] (4.0,1.0) -- node[above, font=\scriptsize] {delete $w$} (5.2,1.0);
\begin{scope}[xshift=6.4cm]
\node[vtx] (u1) at (0,0) {$u$};
\node[vtx] (v1) at (2.6,0) {$v$};
\draw[old] (u1) to[bend left=10] (v1);
\draw[old] (v1) to[bend left=10] (u1);
\draw[old] (u1) to[lp, out=165, in=215] (u1);
\draw[old] (u1) to[lp, out=225, in=275] (u1);
\draw[old] (v1) to[lp, out=15, in=-35] (v1);
\draw[old] (v1) to[lp, out=-45, in=-95] (v1);
\draw[virt] (u1) to[lp, out=65, in=115] (u1);
\draw[virt] (v1) to[lp, out=65, in=115] (v1);
\node[font=\footnotesize] at (1.3,1.75) {$\sigma_1\colon a\mapsto a',\ b\mapsto b'$};
\node[font=\footnotesize] at (1.3,-1.15) {$H_{\sigma_1}$, matrix $\begin{pmatrix}3&1\\1&3\end{pmatrix}$};
\end{scope}
\node[font=\large] at (10.2,0.2) {$+$};
\begin{scope}[xshift=11.2cm]
\node[vtx] (u2) at (0,0) {$u$};
\node[vtx] (v2) at (2.6,0) {$v$};
\draw[old] (u2) to[bend left=10] (v2);
\draw[old] (v2) to[bend left=10] (u2);
\draw[old] (u2) to[lp, out=165, in=215] (u2);
\draw[old] (u2) to[lp, out=225, in=275] (u2);
\draw[old] (v2) to[lp, out=15, in=-35] (v2);
\draw[old] (v2) to[lp, out=-45, in=-95] (v2);
\draw[virt] (u2) to[bend left=45] (v2);
\draw[virt] (v2) to[bend left=45] (u2);
\node[font=\footnotesize] at (1.3,1.75) {$\sigma_2\colon a\mapsto b',\ b\mapsto a'$};
\node[font=\footnotesize] at (1.3,-1.15) {$H_{\sigma_2}$, matrix $\begin{pmatrix}2&2\\2&2\end{pmatrix}$};
\end{scope}
\end{tikzpicture}
\caption{Removing a vertex $w$ (Lemma~\ref{lem:quad-elim}). Black arcs are the arcs at $w$, gray arcs are not at $w$ and
do not change, and blue dashed arcs are virtual arcs. Here $H$ is the graph of Proposition~\ref{prop:identity} for $n=4$, with $d=4$ and $k=2$. Left: the arcs at $w$, with two loops. Middle and right: the two bijections $\sigma_1,\sigma_2$ from
the arcs into $w$ (other than loops) to the arcs out of $w$ join each incoming arc to an outgoing one. Each joined pair
becomes one virtual arc of the smaller graph $H_\sigma$. The $k$ loops at $w$ contribute only the factor
$(x+d-k)\cdots(x+d-1)$ in front of the sum over $\sigma$. In this example, (E) is
$j(H;x)=(x+2)(x+3)\bigl(j(H_{\sigma_1};x)+j(H_{\sigma_2};x)\bigr)$.}
\label{fig:elim}
\end{figure}

\begin{samepage}
\begin{lemma}\label{lem:quad-elim}
Let $H$ be $d$-regular on a vertex set $V$ with $|V|\ge2$, let $w\in V$, and let $k=M_{ww}$ be the number of loops at
$w$. For each bijection $\sigma$ from the $d-k$ non-loop arcs into $w$ to the $d-k$ non-loop arcs out of $w$, let
$H_\sigma$ be the multidigraph on $V\setminus\{w\}$ obtained by deleting $w$ and adding, for every non-loop arc
$e=(u\to w)$, a virtual arc from $u$ to the head of $\sigma(e)$. Then every $H_\sigma$ is $d$-regular,
\begin{equation*}\label{eq:elim}
 j(H;x)=(x+d-k)(x+d-k+1)\cdots(x+d-1)\sum_\sigma j(H_\sigma;x)\tag{E}
\end{equation*}
as polynomials, and
\begin{equation*}\label{eq:elimd}
 j(M)=(-1)^kk!\sum_R\mathrm{count}(R)\,j(M'+R),\qquad
 \mathrm{count}(R)=\frac{\prod_{u\ne w}M_{uw}!\,\prod_{v\ne w}M_{wv}!}{\prod_{u,v\ne w}R_{uv}!},\tag{E$'$}
\end{equation*}
where $M'$ is the restriction of $M$ to $V\setminus\{w\}$ and $R$ runs over the matrices of nonnegative integers on
$(V\setminus\{w\})^2$ with row sums $M_{uw}$ and column sums $M_{wv}$.
\end{lemma}
\end{samepage}

\begin{proof}
(i) \emph{Strands.} We fix transitions $\pi_v$ at all $v\ne w$ and $\pi_w$ at $w$. Start from a non-loop arc $e$ into $w$
and apply $\pi_w$ repeatedly: the walk runs through loops at $w$ (each loop is an arc out of $w$ and then an arc into
$w$) until it reaches a non-loop arc out of $w$. It cannot repeat an arc. Indeed, $e$ is not an arc out of $w$, hence not
a value of $\pi_w$, and $\pi_w$ is injective. As there are finitely many loops, the walk ends. The same argument for
$\pi_w^{-1}$ gives, from each non-loop arc out of $w$, a walk that ends at a non-loop arc into $w$. Therefore distinct walks end at
distinct arcs, and $\pi_w$ maps the set of loops that lie on no walk onto itself. Thus $\pi_w$ splits the arcs at $w$
into $d-k$ \emph{strands} (a non-loop arc in, some loops, a non-loop arc out) and $\cyc_w$ cycles made of loops only.
The map $\sigma(\pi_w)$ that sends the first arc of each strand to its last arc is a bijection.

(ii) \emph{The loops.} For fixed $\sigma$, $\sum_{\pi_w:\,\sigma(\pi_w)=\sigma}x^{\cyc_w}=\prod_{i=0}^{k-1}(x+d-k+i)$.
To see this, we place the $k$ labeled loops one at a time. Loop $i+1$ goes directly after one of the $d-k$ strand
starts or directly after one of the $i$ loops already placed ($d-k+i$ choices, no new cycle), or it opens a new cycle of
loops (weight $x$). Each $\pi_w$ arises exactly once, as removing the loops in reverse order shows.

(iii) \emph{The smaller graph.} At a vertex $v\ne w$, the arcs into $v$ in $H_\sigma$ are those in $H$, with each arc
$w\to v$ replaced by the virtual arc that ends in it. The arcs out of $v$ change in the same way. So the transitions
$\pi_v$, $v\ne w$, form a transition system of $H_\sigma$. The closed trails of $H$ are the $\cyc_w$ cycles of loops
together with, bijectively, the closed trails of $H_\sigma$ (contract each strand to its virtual arc). Summing over the
$\pi_v$ and over $\pi_w$ gives \eqref{eq:elim}. A vertex $v\ne w$ gains $M_{wv}$ virtual arcs in and loses its $M_{wv}$
arcs from $w$. The same holds for the outgoing arcs. So $H_\sigma$ is $d$-regular.

(iv) \emph{At $x=-d$.} The factor in front becomes $(-k)(-k+1)\cdots(-1)=(-1)^kk!$. Let the profile $R$ of $\sigma$ be
the matrix with $R_{uv}$ equal to the number of arcs $e$ from $u$ into $w$ for which $\sigma(e)$ goes to $v$. The number of
$\sigma$ with profile $R$ is $\mathrm{count}(R)$. To build such a bijection, we split the $M_{uw}$ arcs from each $u$ by
their targets ($M_{uw}!/\prod_vR_{uv}!$ ways) and the $M_{wv}$ arcs to each $v$ by their sources ($M_{wv}!/\prod_uR_{uv}!$
ways). Then we match the two parts of each block ($\prod_{u,v}R_{uv}!$ ways). Finally, $M(H_\sigma)=M'+R$.
\end{proof}

Identity \eqref{eq:elim} is a vertex recursion of the circuit partition polynomial of the kind in \cite{LV83}.

\begin{corollary}\label{cor:quad-elim}
In Lemma~\ref{lem:quad-elim}, for every prime $q$,
\[
v_q(j(M))\ge v_q\Bigl(\prod_{u\in V}M_{uw}!\Bigr)+\min_Rv_q\bigl(j(M'+R)\bigr).
\]
\end{corollary}

\begin{proof}
We write $\mathrm{count}(R)=\prod_{u\ne w}M_{uw}!\cdot\prod_{v\ne w}\bigl[M_{wv}!/\prod_{u\ne w}R_{uv}!\bigr]$. Each bracket
is a multinomial coefficient, because column $v$ of $R$ sums to $M_{wv}$. Together with $k!=M_{ww}!$, \eqref{eq:elimd}
writes $j(M)$ as $\pm\prod_{u\in V}M_{uw}!$ times an integer combination of the integers $j(M'+R)$.
\end{proof}

So removing $w$ gains the factorials of the entries of column $w$. If all entries of $M$ are positive and its line sums
are $n$, these are $N$ positive numbers with sum $n$. By its definition in the introduction, $f_q(n,N)$ is the least possible exponent of $q$ in the product of their factorials.

\begin{proposition}\label{prop:quad-ind}
Let $H$ be $n$-regular on $N\ge1$ vertices, with $M_{uv}\ge1$ for all $u,v$ (loops included). Then
$v_q(j(M))\ge\sum_{N'=1}^Nf_q(n,N')$ for every prime $q$.
\end{proposition}

\begin{proof}
Since the entries of a row are at least $1$ and sum to $n$, we have $N\le n$. We use induction on $N$. If $N=1$, $H$ is one
vertex with $n$ loops. A transition system is then a permutation of the loops, and $j(H;x)=x(x+1)\cdots(x+n-1)$. Thus
$j(M)=(-1)^nn!$ and $v_q(j(M))=v_q(n!)=f_q(n,1)$. If $N\ge2$, we pick any vertex $w$. Column $w$ of $M$ has $N$ entries,
each at least $1$, with sum $n$. Therefore $v_q\bigl(\prod_uM_{uw}!\bigr)\ge f_q(n,N)$. Every $M'+R$ is $(N-1)\times(N-1)$,
has all entries at least $M'_{uv}\ge1$, and has all line sums $n$ (row $u$: $(n-M_{uw})+M_{uw}$, column $v$:
$(n-M_{wv})+M_{wv}$). Corollary~\ref{cor:quad-elim} and the induction hypothesis finish the proof.
\end{proof}

Removing one vertex of $K_n^\circ$ gives the exact identity behind Theorem~\ref{thm:C}.

\begin{proposition}\label{prop:identity}
For even $n$, $\Delta_n=(-1)^{n/2+1}(n-1)!\,j(J+I)$, where $J+I$ is of size $n-1$. That is, $L^e_n-L^o_n$ is, up to sign,
$(n-1)!$ times the value at $x=-n$ of the circuit partition polynomial of the $n$-regular digraph on $n-1$ vertices with
one arc from each vertex to each other vertex and two loops at each vertex.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:quad-latin}, $\Delta_n=(-1)^{n/2}j(J_n)$, with $d=n$. We apply \eqref{eq:elimd} at any
vertex $w$. There $k=1$. Every $R$ has all line sums $1$ and is therefore a permutation matrix $P$ of size $n-1$, with
$\mathrm{count}(R)=1$. Thus $j(J_n)=-\sum_Pj(J_{n-1}+P)$. We show that the $(n-1)!$ terms are equal.
By Lemma~\ref{lem:quad-fact}, $j(J_{n-1}+P)=2^{n-1}[x^{J_{n-1}+P}]\det(X)^n$, since $J_{n-1}+P$ has $n-1$ entries equal
to $2$ and
$(-1)^{(n-1)n}=1$. If $P_{u,p(u)}=1$ for a permutation $p$, the substitution $X\mapsto XP$, that is
$x_{uv}\mapsto x_{u,p^{-1}(v)}$, multiplies $\det(X)^n$ by $\det(P)^n=1$ ($n$ is even) and carries the monomial
$x^{J_{n-1}+P}$ to $x^{J_{n-1}+I}$. Hence $j(J_{n-1}+P)=j(J_{n-1}+I)$ for every $P$, so
$j(J_n)=-(n-1)!\,j(J_{n-1}+I)$, and therefore $\Delta_n=(-1)^{n/2}j(J_n)=(-1)^{n/2+1}(n-1)!\,j(J_{n-1}+I)$.
\end{proof}

\section{A quadratic bound}\label{sec:quadratic}

We now read off the bounds, by applying Proposition~\ref{prop:quad-ind} to the matrix $J+I$ of
Proposition~\ref{prop:identity}.

\begin{figure}[t]
\begin{tikzpicture}
\begin{axis}[width=0.8\textwidth, height=0.39\textwidth, xmin=7, xmax=41, ymode=log, log basis y=10, ymin=1, ymax=1000,
  xtick={8,12,...,40}, minor xtick={10,14,...,38}, ytick={1,10,100,1000}, yticklabels={1,10,100,1000},
  xlabel={even order $n$}, ylabel={exponent of $2$ in $D_n$},
  legend style={at={(0.5,-0.32)}, anchor=north, font=\footnotesize, cells={anchor=west}, column sep=1em, draw=black!50}, legend columns=2,
  clip=false]
\addplot[thick, blue!70!black, mark=*, mark size=1.4pt] coordinates {(8,13) (10,22) (12,33) (14,47) (16,64) (18,82) (20,103) (22,127) (24,153) (26,181) (28,211) (30,245) (32,282) (34,319) (36,359) (38,403) (40,448)};
\addlegendentry{this paper (Theorem~\ref{thm:quadratic}(a))}
\addplot[thick, black, dashed, mark=square*, mark size=1.3pt, mark options={solid}] coordinates {(8,10) (10,9) (12,12) (14,12) (16,19) (18,17) (20,20) (22,20) (24,25) (26,24) (28,27) (30,27) (32,36) (34,33) (36,36) (38,36) (40,41)};
\addlegendentry{the most a congruence can see}
\addplot[thick, black!60, densely dotted, mark=triangle*, mark size=1.6pt, mark options={solid}] coordinates {(8,3) (10,3) (12,4) (14,4) (16,7) (18,7) (20,8) (22,8) (24,10) (26,10) (28,11) (30,11) (32,15) (34,15) (36,16) (38,16) (40,18)};
\addlegendentry{Berndsen's bound (2012)}
\addplot[only marks, black, mark=star, mark size=3.5pt, thick] coordinates {(8,17) (10,33)};
\addlegendentry{exact value ($n=8,10$)}
\draw[black!45, dash dot] (axis cs:26,1) -- (axis cs:26,1000);
\node[anchor=south east, font=\small] at (axis cs:25.7,195) {$181$};
\node[anchor=north east, font=\small, fill=white, inner sep=1.5pt] at (axis cs:25.7,900)
  {$n=26$, the smallest open order};
\end{axis}
\end{tikzpicture}
\caption{How far the $2$-part of the count lies beyond what a congruence can see. For each even order $n$ from $8$ to
$40$, the solid line shows the exponent $e$ for which this paper proves that $2^e$ divides $D_n$
(Theorem~\ref{thm:quadratic}(a)). The dashed line shows $v_2(n!)+v_2(n)$: a congruence modulo a divisor of $(n!)^3$
determines $D_n$ at most modulo $2^{v_2(n!)+v_2(n)}$. The dotted line shows Berndsen's bound, and the stars show
the exact exponents at $n=8$ and $n=10$, from the computed $D_8$ and $D_{10}$. The exponent axis is logarithmic: at $n=8$ the three bounds are $13$, $10$ and $3$, and the exact exponent is $17$. At $n=26$, the smallest order at which
the conjecture is open, we prove that $2^{181}$ divides $D_{26}$, while a congruence sees at most $2^{24}$ and $2^{10}$ was
known.}
\label{fig:twoadic}
\end{figure}

\begin{theorem}\label{thm:quadratic}
Let $n\ge2$ be even.
\begin{enumerate}
\item[(a)] For every prime $q$, $v_q(\Delta_n)\ge v_q((n-1)!)+\sum_{N=1}^{n-1}f_q(n,N)$.
\item[(b)] $v_2(\Delta_n)\ge v_2((n-1)!)+n^2/4$.
\item[(c)] If $q=2$ and $n\ge8$, or if $q$ is an odd prime with $3q\le n$, then $v_q(\Delta_n)\ge3v_q(n!)$; that is,
the natural modulus $M_q(n)$ divides $D_n$.
\end{enumerate}
\end{theorem}

Part (c) is Theorem~\ref{thm:B} for $q=2$ and for the odd primes $q\le n/3$. For $q=2$ the right side of (a) is
$1,6,13,24,37$ at $n=2,4,6,8,10$, while the true values of $v_2(\Delta_n)$, from the computed values of
$D_n$ \cite{SW12,Ber12}, are $1,6,15,28,48$.

\begin{proof}
(a) By Proposition~\ref{prop:identity}, $\Delta_n=\pm(n-1)!\,j(J+I)$. Here $J+I$ (of size $n-1$) is the matrix of an
$n$-regular multidigraph with all entries at least $1$. Proposition~\ref{prop:quad-ind} with $N=n-1$ gives (a).

(b) For $m\ge1$, $v_2(m!)\ge\lfloor m/2\rfloor\ge(m-1)/2$. Hence $f_2(n,N)\ge(n-N)/2$, and since $f_2(n,N)$ is an integer,
$f_2(n,N)\ge\lceil(n-N)/2\rceil$. For even $n$,
$\sum_{N=1}^{n-1}\lceil(n-N)/2\rceil=\sum_{i=1}^{n-1}\lceil i/2\rceil=2\binom{n/2}{2}+\frac n2=\frac{n^2}{4}$.

(c) By \eqref{eq:normal} the two statements in (c) are equivalent. We prove the first. As $f_q(n,1)=v_q(n!)$ and
$v_q((n-1)!)=v_q(n!)-v_q(n)$, part (a) shows that it suffices to prove
\begin{equation}\label{eq:Qbound}
Q:=\sum_{N=2}^{n-1}f_q(n,N)\ \ge\ v_q(n!)+v_q(n).
\end{equation}
For $m\ge0$, $v_q(m!)\ge\lfloor m/q\rfloor\ge(m-q+1)/q$, so $f_q(n,N)\ge\lceil(n-N(q-1))/q\rceil$.

\emph{The prime $q=2$, $n\ge8$.} Here $Q\ge\sum_{i=1}^{n-2}\lceil i/2\rceil=n^2/4-n/2$, while $v_2(n!)\le n-1$ and
$v_2(n)\le n/2$. Finally, $n^2/4-n/2\ge(n-1)+n/2$, because $n^2-8n+4\ge0$ for $n\ge8$.

\emph{Odd primes $q$ with $3q\le n$.} Write $n=aq+b$ with $0\le b<q$, so that $3\le a\le n/3$. For $2\le N\le a$,
\[
\Bigl\lceil\frac{n-N(q-1)}{q}\Bigr\rceil=\Bigl\lceil a-N+\frac{b+N}{q}\Bigr\rceil\ge a-N+1,
\]
so $Q\ge\sum_{N=2}^a(a-N+1)=a(a-1)/2$ (the terms with $N>a$ are at least $0$). We now compare this with $v_q(n!)+v_q(n)$ in three cases.
\begin{itemize}
\item If $a<q$, then $n<q^2$, $v_q(n!)=a$, and $v_q(n)\le1$, with equality only if $b=0$. For $a\ge4$,
$a(a-1)/2\ge a+1$. For $a=3$, $b\ne0$ because $n$ is even and $3q$ is odd. Thus $v_q(n)=0$ and $a(a-1)/2=3=v_q(n!)$.
\item If $a\ge q$, then $v_q(n!)=a+v_q(a!)\le a+(a-1)/2$ by Legendre's formula, and $v_q(n)<1+\log_q(a+1)\le1+\log_3(a+1)$, because
$n<(a+1)q$. For $a\ge5$, $a(a-1)/2-a-(a-1)/2-1=(a^2-4a-1)/2>\log_3(a+1)$: this holds at $a=5$, and from $a$ to $a+1$ the left side
grows by $(2a-3)/2\ge7/2$, while the right side grows by less than $1$.
\item The remaining cases have $q\le a\le4$, so $q=3$, $a\in\{3,4\}$, and $n\in\{10,12,14\}$. There the bounds
$f_3(n,N)\ge\lceil(n-2N)/3\rceil$ and $f_3(n,N)\ge0$ give $Q\ge5,8,12$, against $v_3(n!)+v_3(n)=4,6,5$.
\end{itemize}
In all cases \eqref{eq:Qbound} holds.
\end{proof}

The bound $Q\ge a(a-1)/2$ in the proof of (c) uses only $n=aq+b$ with $0\le b<q$. It therefore holds for every prime $q$
and every even $n$, with $a=\lfloor n/q\rfloor$ (the sum is empty when $a\le1$). With $f_q(n,1)=v_q(n!)$ it gives the
following.

\begin{corollary}\label{cor:floor}
For every prime $q$ and every even $n$, with $a=\lfloor n/q\rfloor$,
\[
v_q(\Delta_n)\ge v_q\bigl(n!\,(n-1)!\bigr)+\frac{a(a-1)}2 ,
\]
which is quadratic in $n$ for every fixed prime $q$.
\end{corollary}

Figure~\ref{fig:twoadic} compares the bound (a) for $q=2$ with the natural modulus and with Berndsen's bound.

\section{The odd primes \texorpdfstring{$q$}{q} with \texorpdfstring{$n/3<q<n/2$}{n/3<q<n/2}}\label{sec:sylow}

Let $q$ be an odd prime with $2q<n<3q$. Then $v_q(n!)=v_q((n-1)!)=2$ and $q\nmid n$. The natural modulus is therefore
$M_q(n)=q^2$. By Proposition~\ref{prop:identity} we need $v_q(j(J+I))\ge4$, with $J+I$ of size $n-1$. For $n=3q-1$,
Theorem~\ref{thm:quadratic}(a) already gives $v_q(\Delta_n)\ge7$, more than needed (there $v_q((n-1)!)=f_q(n,1)=f_q(n,2)=2$ and
$f_q(n,3)\ge1$). For $2q<n\le3q-3$, which occurs only for $q\ge5$, vertex removal gives only $v_q(j(J+I))\ge3$
(Lemma~\ref{lem:three} below). We therefore remove all but $2q$ of the vertices at once and use the symmetries of the
remaining $2q$ vertices.

For a vertex set $V=S\sqcup T$ of $H$, an \emph{exit} is an arc from $S$ to $T$ and an \emph{entry} is an arc from $T$
to $S$.

\begin{lemma}\label{lem:quad-split}
Let $H$ be $d$-regular on $V=S\sqcup T$ with $S\ne\emptyset$. Then $j(H;x)=\sum_{\pi_T}x^{\cyc_T}j(H_{\pi_T};x)$, the sum
over the families $\pi_T$ of transitions at the vertices of $T$. Here $\cyc_T$ is the number of closed trails inside $T$,
and $H_{\pi_T}$ is the $d$-regular multidigraph on $S$ formed by the arcs inside $S$ and, for each exit $e$, a virtual
arc from the tail of $e$ to the head of the entry that ends the walk from $e$ by $\pi_T$. Its matrix is $M_S+R$, where
$M_S$ is the restriction of $M$ to $S$, row $u$ of $R$ sums to the number of exits from $u$, and column $v$ of $R$ sums
to the number of entries into $v$.
\end{lemma}

\begin{proof}
From an exit $a_0$, put $a_{i+1}=\pi_{\mathrm{head}(a_i)}(a_i)$ as long as $a_i$ ends in $T$. This step is injective,
and its values start in $T$. Suppose that $a_i=a_l$ with $i<l$ is the first repetition. Then $i=0$, since otherwise
$a_{i-1}=a_{l-1}$. But $a_l$ starts in $T$ and $a_0$ in $S$. Thus the arcs of the walk are distinct, and the walk stops
at an entry. By the same injectivity two walks cannot reach the same entry. By $d$-regularity there are as many
entries as exits, so the walks pair the exits with the entries bijectively. An arc inside $T$ lies on such a walk or on a
closed trail that never meets $S$. Therefore $\cyc_T$ depends only on $\pi_T$. A closed trail that meets $S$ becomes, after
its walks through $T$ are contracted to virtual arcs, one closed trail of $H_{\pi_T}$. The transitions at the vertices of
$S$ are the same objects in $H$ and in $H_{\pi_T}$. Summing over them and over $\pi_T$ gives the claim.
\end{proof}

Lemma~\ref{lem:quad-split} is the vertex recursion behind \eqref{eq:elim}, applied to all the vertices of $T$ at once.

\begin{remark}\label{rem:aut}
An \emph{automorphism} $g$ of $H$ is a permutation of the arcs that comes from a permutation of the vertices and
preserves tails and heads. If $g(T)=T$, it acts on the families $\pi_T$ by $(g\pi_T)_{gw}(ge)=g(\pi_{T,w}(e))$. The walks
of $g\pi_T$ are the $g$-images of those of $\pi_T$. So $\cyc_T$ is constant on orbits. Moreover $g$ maps $H_{\pi_T}$
onto $H_{g\pi_T}$ (the virtual arc of an exit $e$ goes to the virtual arc of $ge$). Therefore $j(H_{\pi_T};x)$ is constant
on orbits, and if $g\pi_T=\pi_T$, then $g$ is an automorphism of $H_{\pi_T}$.
\end{remark}

\begin{lemma}\label{lem:three}
Let $q$ be a prime and $n>2q$. If $H$ is $n$-regular on at least two vertices, with all $M_{uv}\ge1$, then
$v_q(j(M))\ge3$.
\end{lemma}

\begin{proof}
Here $f_q(n,1)=v_q(n!)\ge2$. Also $f_q(n,2)\ge1$, because two parts smaller than $q$ sum to at most $2q-2<n$. Now we
apply Proposition~\ref{prop:quad-ind}.
\end{proof}

\begin{lemma}\label{lem:quad-S}
Let $q$ be an odd prime and $n>2q$. Let $H$ be $n$-regular on $S_0\sqcup S_1$, $|S_0|=|S_1|=q$, with all
$M_{uv}\ge1$ and $M_{ab}=1$ for $a\in S_0$, $b\in S_1$, and let $g$ be an automorphism of $H$ of order $q$ that is a
$q$-cycle on $S_1$ and fixes $S_0$ pointwise. Then $v_q(j(M))\ge4$.
\end{lemma}

\begin{proof}
We apply Lemma~\ref{lem:quad-split} with $(S,T)=(S_0,S_1)$ at $x=-n$ and group the families $\pi_{S_1}$ into
$\langle g\rangle$-orbits, of size $q$ or $1$. An orbit of size $q$ contributes $q$ times $(-n)^{\cyc_{S_1}}
j(H_{\pi_{S_1}};-n)$. Here $H_{\pi_{S_1}}$ lives on the $q\ge3$ vertices of $S_0$ with all entries at least $1$. By
Lemma~\ref{lem:three}, the contribution of such an orbit is therefore divisible by $q^{1+3}$.

Now let $g\pi_{S_1}=\pi_{S_1}$, and let $a\in S_0$. The exits from $a$ are the $q$ arcs $a\to b$, $b\in S_1$. The
$g$-image of the walk from $a\to b$ is the walk of $\pi_{S_1}$ from $g(a\to b)=(a\to gb)$, the only arc from $a$ to $gb$.
This walk ends at the $g$-image of the last arc $b'\to a'$ of the first walk, that is, at the vertex $ga'=a'$. As $g$ is transitive on
$S_1$, the $q$ walks from $a$ all end at one vertex $w\in S_0$. So column $w$ of the matrix of $H_{\pi_{S_1}}$ has an
entry at least $q+1$, and Corollary~\ref{cor:quad-elim} at $w$ gains a factor $q$. On the remaining $q-1\ge2$ vertices,
every $M'+R$ is $n$-regular with all entries at least $1$, as in the proof of Proposition~\ref{prop:quad-ind}. There
Lemma~\ref{lem:three} gives $v_q\ge3$. Hence $v_q(j(H_{\pi_{S_1}}))\ge1+3$, and the contribution of every orbit is
divisible by $q^4$.
\end{proof}

\begin{theorem}\label{thm:quad-P}
Let $q$ be an odd prime and $n$ an even integer with $2q<n<3q$. Then $q^2$ divides $D_n$. As $v_q(n!)=2$ and $q\nmid n$,
this is $M_q(n)\mid D_n$.
\end{theorem}

\begin{proof}
By \eqref{eq:normal} and $v_q(n!\,(n-1)!)=4$ we need $v_q(\Delta_n)\ge6$. By Proposition~\ref{prop:identity},
$\Delta_n=\pm(n-1)!\,j(J+I)$ with $J+I$ of size $n-1$. So it suffices to show $v_q(j(J+I))\ge4$. We write the $n-1$ vertices as
$S\sqcup T$ with $|S|=2q$ and $|T|=t=n-1-2q$. As $n$ is even, $1\le t\le q-2$. By Lemma~\ref{lem:quad-split},
$j(J+I)=\sum_{\pi_T}(-n)^{\cyc_T}j(H_{\pi_T};-n)$, where $H_{\pi_T}$ has the matrix $J+I+R$ of size $2q$, with all line
sums of $R$ equal to $t$.

The group $G=\Sym(S)$ acts on the multidigraph of $J+I$ (loop number $i$ at $v$ goes to loop number $i$ at $gv$) and fixes
$T$ pointwise. We group the families $\pi_T$ into $G$-orbits. An orbit has size $(2q)!/|\Stab(\pi_T)|$, where
$v_q((2q)!)=2$. If $v_q|\Stab(\pi_T)|\le1$, the orbit size is divisible by $q$. By Lemma~\ref{lem:three}, the contribution of the orbit is then
divisible by $q^{1+3}$. Otherwise $\Stab(\pi_T)$ contains a Sylow $q$-subgroup of $\Sym(S)$, which is
generated by two disjoint $q$-cycles. In particular it contains a $q$-cycle $g$ with support $S_1$ that fixes
$S_0=S\setminus S_1$ pointwise. As $g$ fixes $\pi_T$, it is an automorphism of $H_{\pi_T}$ (Remark~\ref{rem:aut}), of order $q$
as $g^q=1$ and $g\ne1$.
Consequently $R_{a,gb}=R_{ga,gb}=R_{a,b}$ for $a\in S_0$ and $b\in S_1$. Thus row $a$ of $R$ is constant on $S_1$, and
$qR_{a,b}\le t<q$ gives $R_{a,b}=0$. So $H_{\pi_T}$ has exactly one arc $a\to b$ for $a\in S_0$, $b\in S_1$.
Lemma~\ref{lem:quad-S} then gives $v_q\ge4$. As the contribution of every orbit is divisible by $q^4$, we obtain
$v_q(j(J+I))\ge4$.
\end{proof}

\section{The prime \texorpdfstring{$q=n/2$}{q=n/2}}\label{sec:twoq}

In this section $q$ is an odd prime and $n=2q$. We prove:

\begin{theorem}\label{thm:twoq}
For every odd prime $q$, $q^2$ divides $D_{2q}$, and for every prime $q\ge5$, $q^3$ divides $D_{2q}$.
\end{theorem}

Here $v_q(n!)=2$ and $v_q(n)=1$, so the natural modulus is $M_q(2q)=q^3$. Theorem~\ref{thm:B} assumes $n\ge8$, so
there $q\ge5$, and Theorem~\ref{thm:twoq} is Theorem~\ref{thm:B} for $q=n/2$. Before this paper, $q\mid D_{2q}$ was known
for every odd prime $q$ \cite[Theorem~3.5]{SW12}, and the full statement for $q=3,5$ followed from the computed values
of $D_6$ and $D_{10}$ \cite{SW12,Ber12}. Since $v_q(n!\,(n-1)!)=3$, we need $\Delta_n$ modulo $q^6$. The arguments of Sections~\ref{sec:quadratic}
and~\ref{sec:sylow} do not supply the required additional $q$-divisibility when $n=2q$: Theorem~\ref{thm:quadratic}(a)
gives only $v_q(\Delta_{2q})\ge1+2+1=4$. Meanwhile, the grouping in Section~\ref{sec:sylow} needs $2q$ vertices,
whereas the matrix $J+I$ of Proposition~\ref{prop:identity} has only $2q-1$. We therefore follow Drisko's method.
The proof proceeds from M\"obius reduction (Section~\ref{ss:mobius}) to the rank-two and rank-three terms
(Section~\ref{ss:ranktwo}), then to rank-one strata (Section~\ref{ss:rankone}), layers and traces
(Section~\ref{ss:layers}), and their evaluation modulo $q$ (Section~\ref{ss:eval}).

A Sylow $q$-subgroup
$P\cong\F_q^6$ of $S_n^3$ acts on the Latin squares, and a M\"obius inversion over its subgroups expresses $\Delta_n$
modulo $q^6$ through the signed numbers $S(H)$ of squares fixed by the subgroups $H$ of rank $1$, $2$ and $3$
(Section~\ref{ss:mobius}). Many of these numbers vanish (Lemma~\ref{lem:vanish}(i)). The subgroups of rank three
contribute a multiple of $q^6$, and the sum over rank two, which we compute in closed form, is divisible by $q^5$ and
therefore contributes a multiple of $q^6$ (Section~\ref{ss:ranktwo}).

Only the rank-one sum can contribute modulo $q^6$ after the rank-two and rank-three terms are removed. Individual
rank-one subgroups contribute multiples of $q^4$, so to determine their sum modulo $q^6$ we must retain cancellation
across subgroups. Their fixed squares split into \emph{strata}. The homogeneous strata and the squares fixed by the
subgroups that fix every symbol together contribute a multiple of $q^6$, by Wilson's theorem, Babbage's congruence and
a congruence for complete maps, while the mixed strata form orbits of size $q^5$ (Section~\ref{ss:rankone}).

The
signed numbers of these orbits turn out to be traces of products of matrices built from the coefficients of minors of
a generic circulant matrix (Section~\ref{ss:layers}), and we compute these traces modulo $q$ in a basis in which every
circulant matrix is triangular (Section~\ref{ss:eval}). The result is
$\Delta_{2q}\equiv q^5\sum_{m=1}^{q-1}m^{-2}\pmod{q^6}$, and the sum vanishes modulo $q$ for $q\ge5$.

\subsection{The M\"obius reduction}\label{ss:mobius}

\begin{lemma}\label{lem:mobius}
Let a finite $q$-group $G$ act on a finite set $\mathcal X$, with a $G$-invariant sign $\eps:\mathcal X\to\{\pm1\}$. For
$H\le G$ put $S_{\mathcal X}(H)=\sum\eps(x)$, the sum over the $x\in\mathcal X$ fixed by every element of $H$. Then
\[
  \sum_{x\in\mathcal X}\eps(x)\ \equiv\ -\!\!\sum_{\substack{1\neq H\le G\\ \text{elementary abelian}}}\!\!(-1)^{r(H)}\,
  q^{\binom{r(H)}{2}}\,S_{\mathcal X}(H) \pmod{|G|},
\]
where $r(H)$ is the rank of $H$.
\end{lemma}

\begin{proof}
A free $G$-orbit has $|G|$ points of the same sign. The free points therefore contribute a multiple of $|G|$. For the
other points we use the M\"obius function $\mu$ of the subgroup lattice of $G$. It satisfies $\sum_{H\le K}\mu(1,H)=[K=1]$
for every $K\le G$, and therefore
\[
\sum_{1\ne H\le G}\mu(1,H)\,S_{\mathcal X}(H)=\sum_{x\in\mathcal X}\eps(x)\sum_{1\ne H\le\Stab(x)}\mu(1,H)
=-\sum_{x:\,\Stab(x)\ne1}\eps(x).
\]
For a $q$-group, $\mu(1,H)=(-1)^rq^{\binom r2}$ if $H$ is elementary abelian of rank $r$, and $\mu(1,H)=0$ otherwise
(P.~Hall \cite{Hal36}). Adding the free points, which contribute a multiple of $|G|$, gives the lemma.
\end{proof}

\emph{The Sylow subgroup.} We index the rows, the columns and the symbols each by $\{0,1\}\times\F_q$, identified with
$[n]$ in the same way for all three, and call the sets $\{a\}\times\F_q$ \emph{blocks}. In particular, the symbol
blocks are $\Sigma_c=\{c\}\times\F_q$, $c\in\{0,1\}$. The group $P=\F_q^6$ of elements $g=(u_0,u_1;v_0,v_1;w_0,w_1)$ acts on
Latin squares by translating within the blocks:
\[
(gL)\bigl((a,x+u_a),(b,y+v_b)\bigr)=g_\Sigma\bigl(L((a,x),(b,y))\bigr),\qquad g_\Sigma(c,z)=(c,z+w_c).
\]
Since $v_q(n!)=2$, $P$ is a Sylow $q$-subgroup of $S_n^3$, and it preserves $\eps$ by \eqref{eq:isotopy}. For $H\le P$
let $\Fix(H)$ be the set of Latin squares fixed by $H$ and $S(H)=\sum_{L\in\Fix(H)}\eps(L)$, which is $S_{\mathcal X}(H)$ of
Lemma~\ref{lem:mobius} for $\mathcal X$ the set of all Latin squares and $G=P$. The coordinates $u_a,v_b,w_c$ restrict
to linear forms $\alpha_a,\beta_b,\gamma_c$ on $H$, its row, column and symbol \emph{characters} (in this section
$\gamma_c$ is a character, not the column permutation of Section~\ref{sec:notation}). A block is fixed
pointwise by $H$ if its character is $0$; otherwise it is one $H$-orbit, and we call it \emph{moving}. For a symbol $(c,z)$ we call $z\in\F_q$ its
\emph{phase}.

\begin{lemma}\label{lem:orbred}
A subgroup of $P$ that fixes a Latin square has rank at most $3$, and
\[
\Delta_{2q}\equiv \sum_{r(H)=1}S(H)-q\sum_{r(H)=2}S(H)+q^3\sum_{r(H)=3}S(H)\pmod{q^6}.
\]
\end{lemma}

\begin{proof}
Let $\mathcal K$ be the kernel of the projection $(\sigma_1,\sigma_2,\sigma_3)\mapsto\sigma_1$ on the autotopism group
$\mathrm{Atp}(L)$ of a Latin square $L$. If $(1,\sigma_2,\sigma_3)\in\mathcal K$ and $\sigma_2(j)=j$ for some column $j$,
then $\sigma_3$ fixes every symbol of column $j$. Thus $\sigma_3=1$, and then $\sigma_2=1$. Hence $\mathcal K$ acts
semiregularly on the columns, and $|\mathcal K|$ divides $n$. Consequently $|\mathrm{Atp}(L)|$ divides $n!\cdot n$, and
$v_q|\mathrm{Atp}(L)|\le v_q(n!)+v_q(n)=3$: the elementary abelian group $\mathrm{Atp}(L)\cap P$ has rank at most
$3$, and the subgroups of rank at least $4$ fix no square. The congruence is now Lemma~\ref{lem:mobius}, whose
coefficients $-(-1)^rq^{\binom r2}$ are $1,-q,q^3$ for $r=1,2,3$.
\end{proof}

\subsection{Signs and complete maps}\label{ss:signs}

The sign of a bijection between two ordered sets of the same size is the sign of the permutation obtained from the
order-preserving identifications. Signs multiply under composition. We order $\F_q$ as $0<1<\dots<q-1$ and list every
subset in increasing order. If $X=X_1\sqcup X_2$ is ordered with $X_1$ first and $f:X\to Y$ maps $X_i$ onto $Y_i$, then
$\sgn f=\theta(Y_1,Y_2)\sgn(f|_{X_1})\sgn(f|_{X_2})$, where $\theta(Y_1,Y_2)$ is the sign of the list ``$Y_1$, then
$Y_2$'' relative to the order of $Y$. Put $\theta(I)=\theta(I,I^c)$ for $I\subseteq\F_q$. As $|I|\,|I^c|$ is even,
$\theta(I)=\theta(I^c,I)=\theta(I^c)$. Counting inversions, we find $\theta(I)=(-1)^{\iota(I)-\binom{|I|}2}$, where $\iota(I)$
is the sum of the representatives of the elements of $I$ in $\{0,\dots,q-1\}$. Let $\chi$ be the Legendre symbol modulo
$q$, with $\chi(0)=0$.

\begin{lemma}\label{lem:signs}
Let $H\le P$ and $L\in\Fix(H)$.
\begin{enumerate}
\item[(a)] Rows of $L$ in one $H$-orbit have equal signs, and so do columns. Therefore $\eps(L)$ is the product of the signs of
one row per row orbit and one column per column orbit (every $H$-orbit has $1$ or $q$ elements, an odd number).
\item[(b)] A permutation $(b,y)\mapsto(\varpi(b),\phi_b(y))$ of $\{0,1\}\times\F_q$ has sign
$(-1)^{[\varpi\ne\mathrm{id}]}\sgn\phi_0\sgn\phi_1$. On $\F_q$, translations are even and $y\mapsto\lambda y$ has sign
$\chi(\lambda)$.
\item[(c)] Interchanging the two blocks of one coordinate (rows, columns or symbols), or rescaling a block by
$(a,x)\mapsto(a,\lambda x)$, is an isotopy $\psi$ that normalizes $P$, and $L\mapsto\psi L$ is a sign-preserving bijection
$\Fix(H)\to\Fix(\psi H\psi^{-1})$. Transposing a square keeps $\eps$ and maps $\Fix(H)$ onto $\Fix(H^T)$, where $H^T$ is
$H$ with its row and column components exchanged.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\sigma\in H$. As $\sigma L=L$, row $\sigma_1(i)$ of $L$ is $\sigma_3\circ(\text{row }i)\circ\sigma_2^{-1}$,
and $\sigma_2,\sigma_3$ are products of $q$-cycles, hence even. (b) A block interchange is a product of $q$
transpositions, an odd number. The rest is Zolotarev's lemma \cite{Zol72}. (c) Conjugation by $\psi$ maps block
translations to block translations, and $\psi$ preserves $\eps$ by \eqref{eq:isotopy}. Transposition exchanges the rows
and the columns and therefore keeps $\eps$.
\end{proof}

A \emph{complete map} of $\F_q$ is a map $h:\F_q\to\F_q$ such that $h$ and $h-\mathrm{id}$ are both bijections (in the usual terms, $h$ is an
orthomorphism of $\F_q$ and $h-\mathrm{id}$ a complete mapping). Put
$\tau_q=\sum_h\sgn(h)\sgn(h-\mathrm{id})$, the sum over all complete maps, and let $t_q$ be the same sum over the
normalized ones, those with $h(0)=0$.

\begin{lemma}\label{lem:complete}
$\tau_q=q\,t_q$ and $t_q\equiv-1\pmod q$. For $\delta\ne0$, the sum of $\sgn(h)\sgn(h-\delta\,\mathrm{id})$ over all
$h$ for which $h$ and $h-\delta\,\mathrm{id}$ are bijections is also $\tau_q$.
\end{lemma}

\begin{proof}
We use the classical identity
\begin{equation}\label{eq:jacobsthal}
 \textstyle\sum_{x\in\F_q}\chi\bigl(x(x+c)\bigr)=-1\qquad(c\ne0),
\end{equation}
which holds because $\chi(x(x+c))=\chi(1+c/x)$ for $x\ne0$ while $1+c/x$ runs over $\F_q\setminus\{1\}$. The group
$\F_q^2$ acts on complete maps by $h\mapsto h(\cdot-a)+b$, keeping both signs. Its subgroup $\{0\}\times\F_q$ acts
freely, and exactly one of its elements makes $h(0)=0$. This gives $\tau_q=q\,t_q$. If $(a,b)\ne0$ fixes $h$, then $a\ne0$ and
$h(x+a)=h(x)+b$ for all $x$, and then $h(x)=\lambda x+e$ with $\lambda=b/a\notin\{0,1\}$. The complete maps that are not
affine therefore form orbits of size $q^2$, while for each $\lambda\notin\{0,1\}$ the maps $\lambda x+e$ form one orbit of
size $q$ and sign $\chi(\lambda(\lambda-1))$, by Lemma~\ref{lem:signs}(b). With \eqref{eq:jacobsthal} this gives
$\tau_q\equiv q\sum_\lambda\chi(\lambda(\lambda-1))=-q\pmod{q^2}$, and dividing by $q$ gives $t_q\equiv-1\pmod q$. For the
last statement, writing $h=\delta h_1$ gives $\sgn(h)\sgn(h-\delta\,\mathrm{id})=\chi(\delta)^2\sgn(h_1)\sgn(h_1-\mathrm{id})$.
\end{proof}

\subsection{Vanishing, and the ranks two and three}\label{ss:ranktwo}

\begin{lemma}\label{lem:vanish}
\textup{(i)} If a nontrivial subgroup $H\le P$ fixes some column (or some row), that is, every element of $H$ fixes it,
then $S(H)=0$. In particular, among the subgroups of rank one only those that move both row blocks and both column blocks
contribute.
\textup{(ii)} If $r(H)=3$, then $P/H$ acts freely on $\Fix(H)$, so $q^3\mid S(H)$.
\textup{(iii)} At rank two,
\[
  \sum_{r(H)=2}S(H)=2q^4(q-1)^5(q-2)(q+1)-8q^3(q-1)^5\tau_q+4q^2(q-1)^4(q!)^2 ,
\]
and $q^5$ divides it.
\end{lemma}

\begin{proof}[Proof of \textup{(i)} and \textup{(ii)}]
(i) If $H$ fixes column $j$, it fixes the $q$ columns of the block that contains $j$. If the row part of $H$ is
trivial, then a fixed square would have an autotopism $(1,\sigma_2,\sigma_3)\ne1$ with $\sigma_2(j)=j$. As in the proof
of Lemma~\ref{lem:orbred}, this forces $\sigma_3=1$ and $\sigma_2=1$. So $\Fix(H)$ is empty. Otherwise $H$ moves a row
block $U$, which is then one $H$-orbit of size $q$. For each column $k$ of the block of $j$, the set $L(U,k)$ of symbols
in the rows of $U$ is one symbol orbit, of size $q$. There are at most $2$ such orbits and $q\ge3$ columns. So there
is a first pair of columns $k_1<k_2$ in the block with $L(U,k_1)=L(U,k_2)$. We exchange the entries of columns $k_1$ and
$k_2$ in the rows of $U$. The exchange gives a Latin square, commutes with $H$ ($H$ fixes $k_1,k_2$ and maps $U$ to itself) and
keeps every set $L(U,k)$. It is therefore an involution of $\Fix(H)$. Being a partial column switch of odd length $q$, it
changes the sign \cite[Lemma~1.11]{SW12}: each of the $q$ rows of $U$ changes by a transposition, while columns
$k_1,k_2$ change by mutually inverse permutations of their common set of symbols
(compare \cite[proof of Theorem~3.8]{SW12}). Hence $S(H)=0$. A fixed row is handled in the same way, with rows and columns exchanged
(Lemma~\ref{lem:signs}(c)). A subgroup $\langle g\rangle$ of rank one with some $u_a=0$ or $v_b=0$ fixes a whole row
block or column block.

(ii) For $L\in\Fix(H)$, $\Stab_P(L)\supseteq H$ has rank at most $3$ by Lemma~\ref{lem:orbred} and therefore equals $H$.
Since $P$ is abelian, $P$ permutes $\Fix(H)$, and the quotient $P/H$, of order $q^3$, acts freely on $\Fix(H)$,
preserving $\eps$.
\end{proof}

\begin{proof}[Proof of \textup{(iii)}]
Let $r(H)=2$. We distinguish row/column character-span dimensions $(1,1)$, $(2,1)$, $(1,2)$ and $(2,2)$.
In the $(2,2)$ case, express the column characters $\beta_0,\beta_1$ in the row-character basis $\alpha_0,\alpha_1$.
The resulting invertible $2\times2$ matrix is monomial, has exactly one zero entry, or has no zero entry.
For each case, $R_*$ denotes the sum of $S(H)$ over its subgroups: the first three give $R_{11}$, $R_{21}$ and $R_{12}$,
and the three matrix types give $R_{\mathrm{mon}}$, $R_{\mathrm{one}}$ and $R_{\mathrm{full}}$.
By (i) we may assume that all row and column characters are
nonzero. Then $\eps(L)$ is the product of the
signs of the rows $(0,0),(1,0)$ and the columns $(0,0),(1,0)$ (Lemma~\ref{lem:signs}(a)). If two of the six characters
form a basis of the dual space $H^*$, then $H$ is the graph of a linear map. We count the subgroups $H$ by the
coordinates of the other four characters in that basis: each choice of these coordinates gives exactly one $H$. Block
interchanges and rescalings of
rows and columns (Lemma~\ref{lem:signs}(c)) map the subgroups with given row and column characters bijectively onto those
with normalized ones, preserving $S(H)$ and permuting the symbol characters. In each case we count the original
row and column character choices before using a normalized representative to calculate their contribution.
These multiplicities and signed filling sums are collected in the table at the end of this proof, with $R_{21}$ and $R_{12}$ combined.
Normalization does not identify those subgroups in the sum: their multiplicity is retained, and the symbol
characters are summed over their transported choices. Two facts hold for
every $L\in\Fix(H)$.

\emph{Fact 1.} No element $g\ne1$ of $H$ fixes all columns and a row: its symbol component would fix the symbols of that
row, hence all symbols, and then $g=1$. Likewise no $g\ne1$ fixes all rows and a column.

\emph{Fact 2.} If $\alpha_a,\beta_b$ are independent, $H$ acts simply transitively on the cells of the block $(a,b)$,
and $L((a,x),(b,y))=(c,z+\lambda x+\mu y)$, with $x,y$ measured from a base cell and $\gamma_c=\lambda\alpha_a+\mu\beta_b$.
The block is \emph{Latin} (no symbol repeats in a row or a column of it) if and only if $\lambda\mu\ne0$. Every filling of this form is fixed by $H$. We call $(\lambda,\mu)$ the
\emph{slopes} of the block. Suppose that all four blocks are of this kind. Each fills every row and column of its block
with an entire symbol block. Adjacent blocks must use different symbol blocks to avoid a repeated symbol in a row or column.
Thus they form a checkerboard: $00,11$ use one symbol block and $01,10$ the other.
Moreover, exactly one of the rows $(0,0),(1,0)$ and exactly one of the columns carry a
block interchange. Lemma~\ref{lem:signs}(b) therefore gives
\begin{equation}\label{eq:affinesign}
  \eps(L)=\textstyle\prod_{a,b}\chi(\lambda_{ab}\mu_{ab}).
\end{equation}

\emph{Rows and columns each span a line.} We count these subgroups $H$ and
their fixed squares. If $\alpha_0,\beta_0$ are dependent, some
$g\ne1$ fixes all rows and columns, and then $\Fix(H)=\emptyset$ by Fact~1. Otherwise, in the basis $\alpha_0,\beta_0$,
we write $\alpha_1=r\alpha_0$, $\beta_1=s\beta_0$ and $\gamma_c=\xi_c\alpha_0+\eta_c\beta_0$ ($rs\ne0$). The block $(a,b)$
then has slopes $(\xi_c/r_a,\eta_c/s_b)$, where $(r_0,r_1)=(1,r)$ and $(s_0,s_1)=(1,s)$. Therefore $\Fix(H)\ne\emptyset$ if
and only if all $\xi_c\eta_c\ne0$. In that case $\Fix(H)$ has $2q^4$ squares (two layouts, four constants), all
even, as the product of the slopes is $(\xi_0\xi_1\eta_0\eta_1/(rs))^2$. These $(q-1)^6$ subgroups give
$R_{11}=2q^4(q-1)^6$.

\emph{Rows span the plane, columns a line.} Now the two row characters are independent and the column
characters are proportional. In the basis $e=\alpha_0$, $f=\alpha_1$ we write $\beta_0=k_0e+k_1f$ and
$\beta_1=s\beta_0$. If $k_1=0$ (or $k_0=0$), then $\ker e$ (or $\ker f$) fixes all columns and a row block, and so
$\Fix(H)=\emptyset$ by Fact~1. For the other $(q-1)^3$ choices, rescale the row blocks and the second column block
to make $\beta_0=\beta_1=e+f$, using Lemma~\ref{lem:signs}(c). The $(q-1)^3$ original choices remain as a multiplicity. For
$\gamma_c=\xi_ce+\eta_cf$ the blocks $(0,b)$ and $(1,b)$ have slopes $(\xi_c-\eta_c,\eta_c)$ and $(\eta_c-\xi_c,\xi_c)$.
Thus $\Fix(H)\ne\emptyset$ if and only if $\xi_c\eta_c(\xi_c-\eta_c)\ne0$ for both $c$. Then
$S(H)=2q^4\chi(\xi_0\eta_0\xi_1\eta_1)$ by \eqref{eq:affinesign}. Over the admissible $(\xi,\eta)$,
$\sum\chi(\xi\eta)=-(q-1)$: the sum over all $\xi\eta\ne0$ is $(\sum_\xi\chi(\xi))^2=0$, and the excluded diagonal $\xi=\eta$
contributes $q-1$. Each of the $(q-1)^3$ choices of $(k_0,k_1,s)$ therefore
gives $2q^4(-(q-1))^2$. In total $R_{21}=2q^4(q-1)^5$. By transposition, $R_{12}=R_{21}$.

\emph{Both span the plane.} The remaining subgroups have independent row characters and independent column characters.
We sort them by the matrix that expresses the column characters in the row basis. In the basis $e=\alpha_0$,
$f=\alpha_1$ we write $\beta_b=k_{b0}e+k_{b1}f$, with $(k_{bj})$ invertible. There are $2(q-1)^2$ monomial matrices,
$4(q-1)^3$ with exactly one zero entry, and $(q-2)(q-1)^3$ with none.

\emph{The matrix is monomial.} Each column character is a multiple of one row character. We normalize $\beta_0=e$,
$\beta_1=f$. The blocks $01,10$ are as in Fact~2, and each of them is therefore filled from one symbol block. A row of row block $0$
meets $01$ in $q$ cells, which hold all of the symbol block of $01$. Its cells in $00$ therefore hold the other symbol block. In
the same way a column of column block $0$ meets $10$, and the cells of $00$ therefore also avoid the symbol block of $10$. Hence
$01$ and $10$ use the same symbol block $\Sigma_c$, and $00$ uses the other one, $\Sigma_{c'}$, as does $11$, which shares
row block $1$ with $10$. In the block $00$ (resp.\ $11$) the cell orbits are the diagonals $y-x=d$,
and $\ker e$ (resp.\ $\ker f$) fixes every cell, hence every symbol of $\Sigma_{c'}$. So $\gamma_{c'}$ vanishes on $\ker e$ and on $\ker f$,
which together span $H$, and $\gamma_{c'}=0$. Then $\gamma_c=\xi e+\eta f$
with $\xi\eta\ne0$, the blocks $01,10$ have slopes $(\xi,\eta),(\eta,\xi)$, and $L((a,x),(a,y))=\phi_{aa}(y-x)$ for
arbitrary bijections $\phi_{aa}:\F_q\to\Sigma_{c'}$. This gives $q^2(q!)^2$ squares. For their signs, note that a block
interchange occurs in exactly one of the rows $(0,0),(1,0)$ and in exactly one of the columns $(0,0),(1,0)$. So the two
rows get opposite factors $(-1)^{[\varpi\ne\mathrm{id}]}$ in Lemma~\ref{lem:signs}(b), and so do the two
columns. Write the factors for the first row and first column as $\epsilon_r,\epsilon_c\in\{\pm1\}$, respectively.
The four signs are
\[
\begin{aligned}
 \text{rows }(0,0),(1,0):\quad&
 \epsilon_r\sgn\phi_{00}\chi(\eta),\qquad
 -\epsilon_r\sgn\phi_{11}\chi(\xi),\\
 \text{columns }(0,0),(1,0):\quad&
 \epsilon_c\chi(-1)\sgn\phi_{00}\chi(\eta),\qquad
 -\epsilon_c\chi(\xi)\chi(-1)\sgn\phi_{11}.
\end{aligned}
\]
Their product is
\[
 \eps(L)=\epsilon_r(-\epsilon_r)\epsilon_c(-\epsilon_c)
 \bigl(\sgn\phi_{00}\sgn\phi_{11}\chi(-1)\chi(\eta)\chi(\xi)\bigr)^2=1.
\]
The two pairs of opposite factors
multiply to $(-1)(-1)=1$, and every other factor occurs twice. All these squares are therefore even. In total, $2(q-1)^2$
matrices, $2$ choices of $c'$, $(q-1)^2$ choices of $(\xi,\eta)$ and $q^2(q!)^2$ squares each give
$R_{\mathrm{mon}}=4q^2(q-1)^4(q!)^2$.

\emph{The matrix has exactly one zero entry.} Here one block is not of the kind in Fact~2: its filling
is given by a map $h$ for which $h$ and $h-\delta\,\mathrm{id}$ are bijections, as in Lemma~\ref{lem:complete}. We
normalize $\beta_0=e$, $\beta_1=e+f$. The blocks $01,10,11$ are as in Fact~2, while on the block $00$ we have
$\alpha_0=\beta_0$. Each of $01,10,11$ is filled from one symbol block. A row of row block $1$ meets $10$ and $11$, and
a column of column block $1$ meets $01$ and $11$; as each holds every symbol once, $11$ uses a different symbol block
from $10$ and from $01$. So $01$ and $10$ use one symbol block $\Sigma_c$ and $11$ uses the other, $\Sigma_{c'}$. A row
of row block $0$ meets $01$ in all of $\Sigma_c$, and its cells in $00$ therefore hold $\Sigma_{c'}$ too. Both symbol blocks are
moving, because a block as in Fact~2 has a nonzero symbol character. Since $\ker e$ fixes the cells of $00$, $\gamma_{c'}=\delta e$ with $\delta\ne0$.
Let $\gamma_c=\xi e+\eta f$. Then $L((0,x),(0,y))=(c',\delta x+h(y-x))$, and the block $00$ is Latin if and only if $h$
and $h_\delta=h-\delta\,\mathrm{id}$ are bijective (the entry in row $x$ of column $y$ has phase $\delta y+h_\delta(y-x)$). The blocks
$01,10,11$ have slopes $(\xi-\eta,\eta)$, $(\eta,\xi)$ and $(-\delta,\delta)$. They must be Latin, which forces
$\xi\eta(\xi-\eta)\ne0$, and each of them has one free constant. Again let
$\epsilon_r,\epsilon_c\in\{\pm1\}$ denote the first row and column block-order factors. Then
\[
\begin{aligned}
 \text{rows }(0,0),(1,0):\quad&
 \epsilon_r\sgn(h)\chi(\eta),\qquad -\epsilon_r\chi(\xi\delta),\\
 \text{columns }(0,0),(1,0):\quad&
 \epsilon_c\sgn(h_\delta)\chi(-1)\chi(\eta),\qquad
 -\epsilon_c\chi(\xi-\eta)\chi(-\delta).
\end{aligned}
\]
Multiplying these four signs, the block-order factors give $1$, as above, and
\[
\begin{aligned}
 \eps(L)&=\sgn(h)\sgn(h_\delta)
 \chi\bigl(\eta^2(\xi\delta)(-1)(\xi-\eta)(-\delta)\bigr)\\
 &=\sgn(h)\sgn(h-\delta\,\mathrm{id})\chi(\xi(\xi-\eta)).
\end{aligned}
\]
Lemma~\ref{lem:complete} gives
$S(H)=q^3\tau_q\chi(\xi(\xi-\eta))$. With $\eta=t\xi$, $\sum\chi(\xi(\xi-\eta))=(q-1)\sum_{t\ne0,1}\chi(1-t)=-(q-1)$.
In total, $4(q-1)^3$ matrices, $2$ choices of $c'$, $q-1$ choices of $\delta$ and the sum of $S(H)$ over $(\xi,\eta)$,
which is $-(q-1)q^3\tau_q$, give $R_{\mathrm{one}}=-8q^3(q-1)^5\tau_q$.

\emph{The matrix has no zero entry.} Here all four blocks are as in Fact~2. Every fixed square is therefore one
checkerboard of four affine blocks, in one of the two layouts (the blocks $00,11$ use $\Sigma_0$ or $\Sigma_1$), and by
\eqref{eq:affinesign} the count reduces to a character sum, computed below. The
ratio $\nu=k_{00}k_{11}/(k_{01}k_{10})\notin\{0,1\}$ is invariant under rescaling, and each $\nu$ comes from $(q-1)^3$
matrices. We normalize $\beta_0=e+f$, $\beta_1=e+\nu f$. For $\gamma_c=\xi e+\eta f$ the slopes in $00,01,10,11$ are
$(\xi-\eta,\eta)$, $((\nu\xi-\eta)/\nu,\eta/\nu)$, $(\eta-\xi,\xi)$ and $(\eta-\nu\xi,\xi)$. In either layout
$\Sigma_c$ contributes $\kappa(\gamma_c)=\chi(-\xi\eta(\xi-\eta)(\nu\xi-\eta))$ to \eqref{eq:affinesign} (on $01,10$ up
to the square $\nu^{-2}$). Moreover $\kappa(\gamma_0)\kappa(\gamma_1)=0$ if and only if $\Fix(H)=\emptyset$. The
two checkerboard layouts and the independent sums over the two symbol characters give
$2q^4\bigl(\sum_{\xi,\eta}\kappa(\xi e+\eta f)\bigr)^2$.

Putting $\eta=t\xi$, we get
$\sum_{\xi,\eta}\kappa(\xi e+\eta f)=\chi(-1)(q-1)\varrho(\nu)$ with $\varrho(\nu)=\sum_t\chi(t(t-1)(t-\nu))$.

For the full second moment, put $\chi_t=\chi(t(t-1))$. Then
\[
\sum_{\nu}\varrho(\nu)^2=\sum_{t,s}\chi_t\chi_s\sum_{\nu}\chi\bigl((t-\nu)(s-\nu)\bigr)
=q\sum_t\chi_t^2-\Bigl(\sum_t\chi_t\Bigr)^2=q(q-2)-1 .
\]
The middle step uses \eqref{eq:jacobsthal}: $\sum_{\nu}\chi((t-\nu)(s-\nu))$ is $q-1$ if $t=s$ and $-1$ otherwise. The
last step uses $\chi_t^2=1$ for $t\notin\{0,1\}$ and $\sum_t\chi_t=-1$, again by \eqref{eq:jacobsthal}.

To restrict to the admissible ratios, remove $\nu=0,1$. Since
$\varrho(0)=-\chi(-1)$ and $\varrho(1)=-1$, we have $\sum_{\nu\ne0,1}\varrho(\nu)^2=q^2-2q-3$. In total, $(q-1)^3$
matrices for each $\nu\notin\{0,1\}$, $2q^4$ squares for each choice of the symbol characters, and the factor
$(q-1)^2\varrho(\nu)^2$ from the sum over them give
$R_{\mathrm{full}}=\sum_{\nu\ne0,1}(q-1)^3\,2q^4(q-1)^2\varrho(\nu)^2=2q^4(q-1)^5(q^2-2q-3)$.

The rank-two contributions are summarized in the following table. The middle two columns
separate the multiplicity of the original row and column characters from the signed sum over symbol characters
and fillings for one such choice. Thus each contribution is their product. In the last row these products are
also summed over $\nu\notin\{0,1\}$.
\begin{center}
\begingroup
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.6}
\begin{tabular}{@{}lccc@{}}
\toprule
Case & Row/column choices & Symbol/filling sum & Contribution\\
\midrule
$R_{11}$ & $(q-1)^2$ & $2q^4(q-1)^4$ & $2q^4(q-1)^6$\\
$R_{21}+R_{12}$ & $2(q-1)^3$ & $2q^4(q-1)^2$ & $4q^4(q-1)^5$\\
$R_{\mathrm{mon}}$ & $2(q-1)^2$ & $2q^2(q-1)^2(q!)^2$ & $4q^2(q-1)^4(q!)^2$\\
$R_{\mathrm{one}}$ & $4(q-1)^3$ & $-2q^3(q-1)^2\tau_q$ & $-8q^3(q-1)^5\tau_q$\\
$R_{\mathrm{full}}$ & $(q-1)^3$ per $\nu$ & $2q^4(q-1)^2\varrho(\nu)^2$ &
$\begin{gathered}2q^4(q-1)^5\\{}\cdot(q^2-2q-3)\end{gathered}$\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
The factor $2$ in the second row counts the two disjoint character-span cases: rows span the plane and columns
a line, or conversely. Transposition makes their signed contributions equal; it does not merge their subgroups.
The symbol/filling sums include both checkerboard layouts where applicable, and retain the character-sum signs
and the $q!$ or complete-map factors calculated above.

\emph{Assembly.} We have $R_{11}+2R_{21}+R_{\mathrm{full}}=2q^4(q-1)^5\bigl((q-1)+2+(q^2-2q-3)\bigr)=2q^4(q-1)^5(q-2)(q+1)$,
and adding $R_{\mathrm{mon}}$ and $R_{\mathrm{one}}$ gives the formula. Each term is divisible by $q^4$. Divided by $q^4$, the
three terms are congruent modulo $q$ to $4$, $-8$ and $4$, as $\tau_q/q\equiv-1$ and $(q-1)!\equiv-1$. So $q^5$ divides
the sum. (At $q=3$, $\tau_3=-3$ and the sum is $62208=2^8\,3^5$.)
\end{proof}

By Lemmas~\ref{lem:orbred} and~\ref{lem:vanish}, $\Delta_{2q}\equiv\sum_{r(H)=1}S(H)\pmod{q^6}$. It remains to sum over
the subgroups of rank one.

\subsection{Rank one: shapes and strata}\label{ss:rankone}

By Lemma~\ref{lem:vanish}(i), a subgroup $\langle g\rangle$ of rank one contributes only if $u_0,u_1,v_0,v_1\ne0$. Its
\emph{shape} is $0$, $B$ or $C$ if it has $0$, $1$ or $2$ nonzero symbol coordinates, respectively. Counting generators and dividing by
$q-1$, there are $(q-1)^3$, $2(q-1)^4$ and $(q-1)^5$ such subgroups of these shapes. Rescaling blocks, and for shape $B$
interchanging the symbol blocks, conjugates every such subgroup to one generated by
\[
\ell_0=(1,1;1,1;0,0),\qquad \ell_B=(1,1;1,1;0,1),\qquad \ell_C=(1,1;1,1;1,1);
\]
so $S$ is constant on each shape (Lemma~\ref{lem:signs}(c)).

\emph{Fixed squares of $\ell$.} Let $\ell\in\{\ell_0,\ell_B,\ell_C\}$ and $L\in\Fix(\langle\ell\rangle)$. For each
block $(a,b)$ and each \emph{offset} $d\in\F_q$ the cells $((a,x),(b,x+d))$ form one orbit. So if
$L((a,0),(b,d))=(c,z)$, then $L((a,x),(b,x+d))=(c,z+w_cx)$, where $w_c\in\{0,1\}$ is the symbol coordinate of $\ell$. Let
$O_{ab}$ be the set of offsets $d$ with $L((a,0),(b,d))\in\Sigma_0$. Every row and every column meets $\Sigma_0$ exactly
$q$ times. Thus $|O_{a0}|+|O_{a1}|=q=|O_{0b}|+|O_{1b}|$, and so $|O_{00}|=|O_{11}|=m$ and $|O_{01}|=|O_{10}|=q-m$ for
some $m\in\{0,\dots,q\}$. We call any quadruple $O=(O_{00},O_{01};O_{10},O_{11})$ of subsets of $\F_q$ with these sizes a
\emph{pattern of size $m$}, and $m$ the \emph{stratum} of $L$; the complement $O^c=(O_{ab}^c)$ of a pattern of size $m$ is
a pattern of size $q-m$. We call the stratum \emph{mixed} if $0<m<q$ and \emph{homogeneous} otherwise. For $\ell_B$, $m$
is the number of fixed symbols in the block $00$. For $\ell_C$, it is the number of diagonals of the block $00$ that map
into $\Sigma_0$.

The entries in $\Sigma_c$ sit at the offsets of $E=O$ (for $c=0$) or $E=O^c$ (for $c=1$). If $\Sigma_c$ is moving
($w_c=1$), then $L((a,x),(b,x+d))=(c,x+h_{ab}(d))$ for maps $h_{ab}:E_{ab}\to\F_q$. If it is fixed, then
$L((a,x),(b,x+d))=\phi_{ab}(d)$ for maps $\phi_{ab}:E_{ab}\to\Sigma_c$. Every row and every column of $L$ contains
each symbol exactly once if and only if, for both $c$:
\begin{enumerate}
 \item[(L1)] for each $a$, $d\mapsto h_{ab}(d)$ (resp.\ $\phi_{ab}(d)$) is a bijection $E_{a0}\sqcup E_{a1}\to\F_q$
       (resp.\ $\to\Sigma_c$);
 \item[(L2)] for each $b$, $d\mapsto h_{ab}(d)-d$ (resp.\ $\phi_{ab}(d)$) is a bijection $E_{0b}\sqcup E_{1b}\to\F_q$
       (resp.\ $\to\Sigma_c$).
\end{enumerate}
Here (L2) comes from column $(b,y)$, which meets the offset $d$ of the block $(a,b)$ in row $(a,y-d)$, with phase
$y+h_{ab}(d)-d$. A family $h=(h_{ab})$ satisfying (L1) and (L2) on a pattern $E$ is a \emph{layer} on $E$, and a family
$\phi$ satisfying the versions in parentheses is a \emph{fixed layer}. Ordering $E_{a0}\sqcup E_{a1}$ and
$E_{0b}\sqcup E_{1b}$ with the first set first, we give a layer $h$ the \emph{sign} $\omega(h)$, the product of the signs
of its two (L1) bijections and its two (L2) bijections, and the \emph{phase sums} $\Phi_{ab}(h)=\sum_{d\in E_{ab}}h_{ab}(d)$.

\begin{lemma}\label{lem:factor}
For $\ell\in\{\ell_0,\ell_B,\ell_C\}$ and $L\in\Fix(\langle\ell\rangle)$, $\eps(L)$ is the product of $\omega(h)$ over
the moving symbol blocks of $L$ (and is $1$ if there are none).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:signs}(a) we may use the rows $(a,0)$ and the columns $(b,0)$. In column $(b,0)$ we index the rows of
each block by $d=-x$, which changes its sign by $\chi(-1)^2=1$. Then row $(a,0)$ sends column $(b,d)$, and column $(b,0)$
sends row $(a,d)$, to the entry of offset $d$ in the block $(a,b)$, read as $h_{ab}(d)$, resp.\ $h_{ab}(d)-d$, or as
$\phi_{ab}(d)$. By the rule for disjoint unions, each of these four signs is the product of its two layer parts and of the
sign of the shuffle that lists the $\Sigma_0$-positions first. For a set $Y\subseteq\F_q$ let $\mathrm{inv}(Y)$ count the
pairs $d'<d$ with $d'\notin Y\ni d$. The shuffle for row $a$ has $\mathrm{inv}(O_{a0})+\mathrm{inv}(O_{a1})+|O_{a1}|\,
|O^c_{a0}|$ inversions, and that for column $b$ has $\mathrm{inv}(O_{0b})+\mathrm{inv}(O_{1b})+|O_{1b}|\,|O^c_{0b}|$.
The total, $2\sum_{ab}\mathrm{inv}(O_{ab})+2(q-m)^2+2m^2$, is even. Finally, a fixed layer contributes $+1$. Indeed, with
$Y=\phi_{00}(E_{00})$, (L1) and (L2) give $\phi_{01}(E_{01})=\phi_{10}(E_{10})=\Sigma_c\setminus Y$ and
$\phi_{11}(E_{11})=Y$. The rows $0$ and the columns $0$ each contribute $\theta(Y,\Sigma_c\setminus Y)$, the rows $1$
and the columns $1$ each contribute $\theta(\Sigma_c\setminus Y,Y)$, and each $\sgn\phi_{ab}$ occurs twice.
\end{proof}

\begin{lemma}\label{lem:strata}
\textup{(a)} $S(\langle\ell_0\rangle)=\binom{2q}q(q!)^4=(2q)!\,(q!)^2$, and every square fixed by $\ell_0$ is even.
\textup{(b)} For $\ell\in\{\ell_B,\ell_C\}$, a square $L\in\Fix(\langle\ell\rangle)$ of mixed stratum has
$\Stab_P(L)=\langle\ell\rangle$. So the squares of mixed stratum $m$ form $P$-orbits of size $q^5$, each of constant
sign.
\textup{(c)} The homogeneous strata contribute exactly $2(q!)^2\tau_q^2$ to $S(\langle\ell_B\rangle)$ and $2\tau_q^4$ to
$S(\langle\ell_C\rangle)$.
\end{lemma}

\begin{proof}
(a) Here $L((a,x),(b,y))=f_{ab}(y-x)$ with injective maps $f_{ab}$ from $\F_q$ to the symbols. With $Y=f_{00}(\F_q)$, the rows and columns force
$f_{11}(\F_q)=Y$ and $f_{01}(\F_q)=f_{10}(\F_q)=Y^c$. Conversely, any $q$-set $Y$ of symbols and four such bijections give
a fixed Latin square. This gives $\binom{2q}{q}(q!)^4$ squares. Since $\ell_0$ fixes every symbol, $\eps=1$ by
Lemma~\ref{lem:factor}.

(b) Let $g=(u_0,u_1;v_0,v_1;w_0,w_1)$ fix $L$. It sends the cells of offset $d$ in the block $(a,b)$ to those of offset
$d+v_b-u_a$, and $\Sigma_0$ to itself. Therefore $O_{ab}+(v_b-u_a)=O_{ab}$. For $\ell_B$, $g$ maps the block $00$ to itself.
The translation $w_0$ of $\Sigma_0$ therefore preserves the $m$ fixed symbols of the block $00$, and $w_0=0$ as $0<m<q$.
Each $O_{ab}$ is a nonempty proper subset of $\F_q$. Since $q$ is prime, a nonzero translation of $\F_q$ has the single
orbit $\F_q$ and fixes no such subset. It follows that $v_b=u_a$ for all $a,b$, and all four equal some
$s_0\in\F_q$. A moving entry $(c,x+z)$ at $((a,x),(b,x+d))$ goes to $(c,x+z+w_c)$, which must be the entry $(c,x+s_0+z)$
at $((a,x+s_0),(b,x+s_0+d))$. Thus $w_c=s_0$, and $g\in\langle\ell\rangle$. As $P$ is abelian, it permutes
$\Fix(\langle\ell\rangle)$, keeping strata and $\eps$.

(c) For $m=q$, $O=(\F_q,\emptyset;\emptyset,\F_q)$. By (L1) and (L2), a moving layer on $O$ or $O^c$ is a pair of
complete maps $h_{00},h_{11}$ (resp.\ $h_{01},h_{10}$), of sign $\prod\sgn(h_{ab})\sgn(h_{ab}-\mathrm{id})$. A fixed
layer on $O$ is a pair of bijections $\F_q\to\Sigma_0$. By Lemma~\ref{lem:factor}, the stratum $m=q$ contributes
$\tau_q^4$ for $\ell_C$ and $(q!)^2\tau_q^2$ for $\ell_B$. Interchanging the symbol blocks (for $\ell_C$) or the column
blocks (for $\ell_B$) commutes with $\ell$, keeps $\eps$, and exchanges the strata $m$ and $q-m$. Hence the stratum
$m=0$ contributes the same.
\end{proof}

For $0<m<q$ let $N_{B,m}$ (resp.\ $N_{C,m}$) be the signed number of $P$-orbits of squares of mixed stratum $m$ fixed by
$\ell_B$ (resp.\ $\ell_C$), and let $N_B=\sum_{0<m<q}N_{B,m}$ and $N_C=\sum_{0<m<q}N_{C,m}$. By Lemma~\ref{lem:strata},
as integers,
\begin{equation}\label{eq:SBSC}
  S(\langle\ell_B\rangle)=2(q!)^2\tau_q^2+q^5N_B,\qquad
  S(\langle\ell_C\rangle)=2\tau_q^4+q^5N_C .
\end{equation}

\begin{proposition}\label{prop:rankone}
$\Delta_{2q}\equiv q^5(2N_B-N_C)\pmod{q^6}$. Hence $q^2\mid D_{2q}$ and $D_{2q}/q^2\equiv(2N_B-N_C)/2\pmod q$.
\end{proposition}

\begin{proof}
By the count of shapes, Lemma~\ref{lem:strata}(a) and \eqref{eq:SBSC}, the sum of $S(H)$ over the subgroups of rank one
is $\Xi+q^5\bigl(2(q-1)^4N_B+(q-1)^5N_C\bigr)$, where
\[
\Xi=(q-1)^3\tbinom{2q}{q}(q!)^4+4(q-1)^4(q!)^2\tau_q^2+2(q-1)^5\tau_q^4 .
\]
With $q!=q\,(q-1)!$ and $\tau_q=q\,t_q$,
\[
 \Xi/q^4=(q-1)^3\Bigl[2\bigl(((q-1)!)^2+(q-1)t_q^2\bigr)^2+\Bigl(\tbinom{2q}{q}-2\Bigr)((q-1)!)^4\Bigr].
\]
Here $((q-1)!)^2+(q-1)t_q^2\equiv1-1=0\pmod q$, by Wilson's theorem and Lemma~\ref{lem:complete}. Moreover
$\binom{2q}{q}=2\prod_{i=1}^{q-1}(1+q/i)\equiv2\bigl(1+q\sum_{i=1}^{q-1}1/i\bigr)\equiv2\pmod{q^2}$, because
$\sum_{i=1}^{q-1}1/i\equiv0\pmod q$ (pair $i$ with $q-i$). This congruence for $\binom{2q}{q}$, equivalently
$\binom{2q-1}{q-1}\equiv1\pmod{q^2}$, is due to Babbage \cite{Bab19}. Hence
$q^6\mid\Xi$. Also $2(q-1)^4\equiv2$ and $(q-1)^5\equiv-1\pmod q$, and therefore
$\Delta_{2q}\equiv q^5(2N_B-N_C)\pmod{q^6}$.

Finally, $(2q)!\,(2q-1)!=q^3\Lambda$, where $\Lambda$ is $2$ times the product of the integers in four complete systems of
nonzero residues modulo $q$. Thus $\Lambda\equiv2(-1)^4=2\pmod q$ by Wilson's theorem. By \eqref{eq:normal}, $q^3\Lambda\,D_{2q}\equiv q^5(2N_B-N_C)\pmod{q^6}$. This
gives $q^2\mid D_{2q}$ and then $\Lambda\,D_{2q}/q^2\equiv2N_B-N_C\pmod q$. As $\Lambda\equiv2\pmod q$, this is the
statement.
\end{proof}

\subsection{Layers and traces}\label{ss:layers}

To count the mixed orbits, we choose in each of them the squares whose pattern and layers are centered. A pattern
is \emph{centered} if every $O_{ab}$ has element sum $s(O_{ab})=0$ in $\F_q$ (then $O^c$ is centered too). A
layer is \emph{centered} if all its phase sums vanish. For a centered pattern $E$ let $\Omega(E)=\sum_h\omega(h)$, the
sum over the centered layers $h$ on $E$.

\begin{lemma}\label{lem:layers}
For $0<m<q$, with sums over the centered patterns $O$ of size $m$,
\[
 N_{B,m}=(q-1)!\,m!\,(q-m)!\sum_O\Omega(O^c),\qquad N_{C,m}=\sum_O\Omega(O)\,\Omega(O^c).
\]
\end{lemma}

\begin{proof}
A square of mixed stratum $m$ fixed by $\ell_C$ is a pattern $O$ of size $m$ with layers $h^{(0)}$ on $O$ and $h^{(1)}$ on
$O^c$, of sign $\omega(h^{(0)})\omega(h^{(1)})$. A square fixed by $\ell_B$ is a pattern $O$ with a fixed layer $\phi$ on $O$ and
a layer $h$ on $O^c$, of sign $\omega(h)$ (Lemma~\ref{lem:factor}). The element $g\in P$ sends these data to
$O_{ab}+(v_b-u_a)$, $h^{(c)}_{ab}(\cdot-v_b+u_a)+w_c-u_a$ and $g_\Sigma\circ\phi_{ab}(\cdot-v_b+u_a)$. The elements with $u_0=0$
form a transversal of $\langle\ell\rangle$ in $P$. By Lemma~\ref{lem:strata}(b), they act simply transitively on each
mixed orbit.

We proceed in three steps: center the pattern using row and column translations with $u_0=0$;
center each moving layer using symbol translations; then count the centered squares remaining in each orbit.
There will be one for shape $C$ and $q$ for shape $B$: the residual translation $w_0$ of the fixed symbol block
in shape $B$ accounts for the division by $q$ in $N_{B,m}$.

For a moving layer on $E$, each bijection in (L1)
has image $\F_q$, whose element sum is $0$ because $q$ is odd. The same holds for each bijection in (L2). Thus
\[
 \sum_{a,b}\sum_{d\in E_{ab}}h_{ab}(d)=0,
 \qquad
 \sum_{a,b}\sum_{d\in E_{ab}}\bigl(h_{ab}(d)-d\bigr)=0.
\]
Subtracting gives $\sum_{ab}\sum_{d\in E_{ab}}d=0$, and therefore $\sum_{ab}s(O_{ab})=0$.
For $\ell_C$ we take $E=O$, and for $\ell_B$ we take $E=O^c$ and
use $s(O^c_{ab})=-s(O_{ab})$. Let $\bar o_{ab}=s(O_{ab})/|O_{ab}|$ be the mean of
$O_{ab}$ (the sizes $m$ and $q-m$ are nonzero in $\F_q$, as $0<m<q$). Since $q-m=-m$ in $\F_q$, the relation $\sum_{ab}s(O_{ab})=0$ reads
$m(\bar o_{00}-\bar o_{01}-\bar o_{10}+\bar o_{11})=0$, and so $\bar o_{00}-\bar o_{01}-\bar o_{10}+\bar o_{11}=0$. Therefore $(u_0,u_1,v_0,v_1)=(0,\bar o_{10}-\bar o_{00},-\bar o_{00},-\bar o_{01})$ is the unique choice with
$u_0=0$ that centers $O$. For a centered pattern, (L1) and (L2) give $\Phi_{a0}+\Phi_{a1}=0=\Phi_{0b}+\Phi_{1b}$ for a
moving layer. Its phase sums thus vanish once $\Phi_{00}$ does. Moreover, $w_c$ adds $|E_{00}|\,w_c$ to $\Phi_{00}$. We
conclude that each mixed $\ell_C$-orbit contains exactly one square with $O,h^{(0)},h^{(1)}$ centered, and each mixed
$\ell_B$-orbit contains exactly $q$ (differing in $w_0$).

For a centered pattern, a fixed layer is a choice of
$Y=\phi_{00}(O_{00})\subseteq\Sigma_0$ with $|Y|=m$ and of four bijections onto $Y$ or its complement. There are
$\binom qm(m!)^2((q-m)!)^2=q!\,m!\,(q-m)!$ such choices. As each mixed $\ell_B$-orbit contains exactly $q$ centered squares, dividing by $q$
gives $N_{B,m}$. For $\ell_C$, the layers $h^{(0)}$ on $O$ and $h^{(1)}$ on $O^c$ can be chosen independently, which gives
$N_{C,m}$.
\end{proof}

\emph{Trace forms.} Lemma~\ref{lem:layers} expresses the mixed-orbit counts through signed layer counts
$\Omega(E)$. We now encode the bijections of a layer by coefficients of minors, so that summing over centered
patterns becomes a matrix trace. These identities are over the integers; we reduce them modulo $q$ only in
Section~\ref{ss:eval}.
For $0<k<q$ and $k$-subsets $Y,I,J$ of $\F_q$ let $Z_Y(I,J)$ be the sum of
$\sgn(h)\sgn(h-\mathrm{id})$ over the bijections $h:Y\to I$ for which $h-\mathrm{id}:Y\to J$ is also a bijection. Let
$\Gamma(x)=\sum_{d\in\F_q}x_dT_d$, with independent variables $x_d$ and the $q\times q$ matrices $(T_d)_{ij}=[i-j=d]$ on
$\F_q$. Thus $\Gamma(x)$ is a generic circulant matrix. We write $[x^Y]$ for the coefficient of $\prod_{d\in Y}x_d$,
and $\Gamma(x)[I,J]$ for the submatrix with rows $I$ and columns $J$.

Let $\mathcal C_m$ be the set of centered $m$-subsets of $\F_q$, and $K=|\mathcal C_m|$.
A nonzero translation generates the additive group of $\F_q$, so it fixes no nonempty proper subset.
Since $0<m<q$, each translation orbit of $m$-subsets has $q$ members. Translation changes the element sum by $m$
times the shift, so exactly one member is centered. Hence $K=\binom qm/q$.

For $X\in\mathcal C_m$ let $\mathcal A_X$ and $\mathcal B_X$ be the
$\mathcal C_m\times\mathcal C_m$ matrices
\[
  \mathcal A_X(I,J)=Z_X(I,J),\qquad \mathcal B_X(I,J)=\theta(I)\theta(J)Z_{X^c}(I^c,J^c),
\]
and put $\mathcal E=\sum_{X\in\mathcal C_m}\mathcal A_X$ and $\mathcal F=\sum_{X\in\mathcal C_m}\mathcal B_X$.
The matrices $\mathcal A_X,\mathcal B_X,\mathcal E,\mathcal F$ have their rows and columns indexed by
$\mathcal C_m$, so they have size $K\times K$.

Put $\mathcal U=\sum_{X\in\mathcal C_m}\mathcal A_X\otimes\mathcal B_X$ and let $\mathcal S$ be the swap of the two tensor
factors: $\mathcal S(\mathbf e_I\otimes\mathbf e_J)=\mathbf e_J\otimes\mathbf e_I$, where $\mathbf e_I$ is the basis vector indexed by $I\in\mathcal C_m$.
The rows and columns of $\mathcal U$ and $\mathcal S$ are indexed by
ordered pairs from $\mathcal C_m$, so they have size $K^2\times K^2$.

\begin{lemma}\label{lem:traces}
\textup{(a)} $Z_Y(I,J)=[x^Y]\det\Gamma(x)[I,J]$.
\textup{(b)} For a centered pattern $O$ of size $m$ put $X_1=O_{00}$, $X_2=O_{01}^c$, $X_3=O_{10}^c$, $X_4=O_{11}$, all in
$\mathcal C_m$. Then
$\Omega(O)=\mathrm{tr}(\mathcal A_{X_1}\mathcal B_{X_3}^T\mathcal A_{X_4}\mathcal B_{X_2}^T)$ and
$\Omega(O^c)=\mathrm{tr}(\mathcal B_{X_1}\mathcal A_{X_3}^T\mathcal B_{X_4}\mathcal A_{X_2}^T)$.
\textup{(c)} $\mathcal A_X^T=\mathcal A_{-X}$ and $\mathcal B_X^T=\mathcal B_{-X}$, so $\mathcal E,\mathcal F,\mathcal U$
are symmetric.
\textup{(d)} As integers, $\sum_O\Omega(O^c)=\mathrm{tr}((\mathcal E\mathcal F)^2)$ and
$N_{C,m}=\mathrm{tr}((\mathcal U\mathcal S)^4)$.
\end{lemma}

\begin{proof}
(a) A term of $\det\Gamma(x)[I,J]$ is a bijection $f:I\to J$ of weight $\sgn(f)\prod_{i\in I}x_{i-f(i)}$. It gives the
monomial $\prod_{d\in Y}x_d$ if and only if the differences $i-f(i)$ are distinct and form $Y$. Then $h(i-f(i))=i$ defines
$h:Y\to I$ with $h-\mathrm{id}=f\circ h:Y\to J$. Conversely, $f=(h-\mathrm{id})\circ h^{-1}$. Finally,
$\sgn f=\sgn(h)\sgn(h-\mathrm{id})$.

(b) Let $E$ be a centered pattern, $k=|E_{00}|$, and $h$ a centered layer on $E$. The images $I_{ab}=h_{ab}(E_{ab})$ and
the difference sets $J_{ab}=(h_{ab}-\mathrm{id})(E_{ab})$ are centered, and (L1), (L2) say $I_{a1}=I_{a0}^c$ and
$J_{1b}=J_{0b}^c$. Put $I=I_{00}$, $J=J_{00}$, $J^*=J_{01}^c$ and $I^*=I_{10}^c$, all in $\mathcal C_k$. By the rule for
disjoint unions (Section~\ref{ss:signs}), $\omega(h)=\theta(I)\theta(J)\theta(J^*)\theta(I^*)\prod_{ab}\sgn(h_{ab})\sgn(h_{ab}-\mathrm{id})$.
Therefore $\Omega(E)$ is the sum over $I,J,I^*,J^*\in\mathcal C_k$ of
\[
Z_{E_{00}}(I,J)\,\bigl[\theta(I^*)\theta(J)Z_{E_{10}}(I^{*c},J^c)\bigr]\,Z_{E_{11}}(I^*,J^*)\,
\bigl[\theta(I)\theta(J^*)Z_{E_{01}}(I^c,J^{*c})\bigr].
\]
For $E=O$, since $E_{00}=X_1$, $E_{11}=X_4$, $E_{10}=X_3^c$ and $E_{01}=X_2^c$, the four factors are
$\mathcal A_{X_1}(I,J)$, $\mathcal B_{X_3}(I^*,J)$, $\mathcal A_{X_4}(I^*,J^*)$ and $\mathcal B_{X_2}(I,J^*)$, and the sum over
$I,J,I^*,J^*$ is the first trace. For $E=O^c$, we re-index $\mathcal C_{q-m}$ by $\mathcal C_m$ through $I\mapsto I^c$.
As $\theta(I^c)=\theta(I)$, the four factors, in the order of the trace, become $\Theta\mathcal B_{X_1}\Theta$,
$\Theta\mathcal A_{X_3}^T\Theta$, $\Theta\mathcal B_{X_4}\Theta$ and $\Theta\mathcal A_{X_2}^T\Theta$ with
$\Theta=\mathrm{diag}(\theta(I))$, and the $\Theta$'s cancel in the trace.

(c) The map $h\mapsto(h-\mathrm{id})\circ(-\mathrm{id})$ sends the maps counted by $Z_Y(J,I)$ bijectively to those counted
by $Z_{-Y}(I,J)$, exchanging the roles of $h$ and $h-\mathrm{id}$. The two negations of the domain have equal signs. Also
$-X\in\mathcal C_m$ and $(-X)^c=-(X^c)$.

(d) The centered patterns correspond bijectively to the quadruples $(X_1,\dots,X_4)\in\mathcal C_m^4$. Summing (b) gives
$\sum_O\Omega(O^c)=\mathrm{tr}(\mathcal F\mathcal E^T\mathcal F\mathcal E^T)=\mathrm{tr}((\mathcal E\mathcal F)^2)$ by (c).
By Lemma~\ref{lem:layers}, $N_{C,m}=\sum_O\Omega(O)\Omega(O^c)$.
For a fixed quadruple $(X_1,X_2,X_3,X_4)$, part (b) and the identity
$\mathrm{tr}(P)\mathrm{tr}(Q)=\mathrm{tr}(P\otimes Q)$ give
\[
\begin{aligned}
 \Omega(O)\Omega(O^c)=\mathrm{tr}\bigl(&
 (\mathcal A_{X_1}\otimes\mathcal B_{X_1})
 (\mathcal B_{X_3}^T\otimes\mathcal A_{X_3}^T)\\
 &\cdot(\mathcal A_{X_4}\otimes\mathcal B_{X_4})
 (\mathcal B_{X_2}^T\otimes\mathcal A_{X_2}^T)\bigr).
\end{aligned}
\]
Since the four subsets defining a centered pattern are independent subject to their prescribed sizes and zero element
sums, the four $X_i$ range independently over $\mathcal C_m$. Summing each of the first and third factors over its own index
gives $\mathcal U$; summing each of the second and fourth gives $\mathcal S\mathcal U^T\mathcal S$, since
$\mathcal B^T\otimes\mathcal A^T=\mathcal S(\mathcal A\otimes\mathcal B)^T\mathcal S$. Hence
\[
 N_{C,m}=\mathrm{tr}\bigl(\mathcal U\cdot\mathcal S\mathcal U^T\mathcal S
                   \cdot\mathcal U\cdot\mathcal S\mathcal U^T\mathcal S\bigr)
        =\mathrm{tr}((\mathcal U\mathcal S)^4),
\]
using $\mathcal U^T=\mathcal U$ from (c) and $\mathcal S^2=1$.
\end{proof}

\subsection{Evaluation modulo \texorpdfstring{$q$}{q}}\label{ss:eval}

\begin{proposition}\label{prop:zeval}
$N_{B,m}\equiv N_{C,m}\equiv 1/m^2\pmod q$ for $0<m<q$.
\end{proposition}

\begin{proof}
By Lemmas~\ref{lem:layers} and~\ref{lem:traces} we must evaluate $\mathrm{tr}((\mathcal E\mathcal F)^2)$ and
$\mathrm{tr}((\mathcal U\mathcal S)^4)$ in $\F_q$.

\emph{Full operators.} We index by all $m$-subsets of $\F_q$ and let $A(x)_{I,J}=\det\Gamma(x)[I,J]$ and
$B(x)_{I,J}=\theta(I)\theta(J)\det\Gamma(x)[I^c,J^c]$ (matrices of integer polynomials), and for an $m$-subset $X$ let
$\widehat{\mathcal A}_X=[x^X]A(x)$ and $\widehat{\mathcal B}_X=[x^{X^c}]B(x)$. By Lemma~\ref{lem:traces}(a), a nonzero
entry $\widehat{\mathcal A}_X(I,J)$ needs $s(I)-s(J)=s(X)$, and a nonzero entry $\widehat{\mathcal B}_X(I,J)$ needs
$s(I^c)-s(J^c)=s(X^c)$. This is the same condition. Now we reduce modulo $q$. Let $V=\F_q^{\,q}$ with basis
$(\mathbf e_i)_{i\in\F_q}$, $W=\wedge^mV$ with basis $(\mathbf e_I)$, and $W_s=\langle\mathbf e_I:s(I)=s\rangle$. For
centered $X$ both operators preserve every $W_s$, and their matrices on $W_0$ are $\mathcal A_X$ and $\mathcal B_X$. So
$\widehat{\mathcal E}=\sum_{X\in\mathcal C_m}\widehat{\mathcal A}_X$, $\widehat{\mathcal F}=\sum_{X\in\mathcal C_m}
\widehat{\mathcal B}_X$ and $\widehat{\mathcal U}=\sum_{X\in\mathcal C_m}\widehat{\mathcal A}_X\otimes\widehat{\mathcal B}_X$
restrict to $\mathcal E$, $\mathcal F$ on $W_0$ and to $\mathcal U$ on $W_0\otimes W_0$, which the swap also preserves.

\emph{A triangular basis.} As $T_1^q=1$, in characteristic $q$ we have $(T_1-1)^q=0$. We fix a basis
$\mathbf b_1,\dots,\mathbf b_q$ of $V$ in which $T_1-1$ is strictly upper triangular. Then every $T_d=T_1^d$ and every
$T_d^T=T_{-d}$ is upper unitriangular in this basis. Here the transpose refers to the original cyclic basis.
Consequently $\Gamma(x)$ and the operator with standard matrix
$\Gamma(x)^T$ are upper triangular with all diagonal entries equal to $\sum_dx_d$. In particular, $\det\Gamma(x)=(\sum_dx_d)^q$ in $\F_q[x]$. Fix
a total order $\preceq$ on the $m$-subsets of $\{1,\dots,q\}$ that refines the componentwise order of their increasing
lists. If an operator is upper triangular in $(\mathbf b_j)$, its $m$-th exterior power has, in the basis
$\mathbf b_R=\wedge_{j\in R}\mathbf b_j$, entries only from $\mathbf b_R$ to $\mathbf b_{R'}$ with $R'\preceq R$. Indeed, the entry is the minor on the rows $R'$ and the
columns $R$. A nonzero term of this minor matches the elements of $R$ with those of $R'$ so that each element of $R'$ is
at most its partner, which forces the $k$th smallest element of $R'$ to be at most the $k$th smallest element of $R$
for every $k$. The diagonal entries are products of $m$ diagonal entries. So $A(x)=\wedge^m\Gamma(x)$ is upper
triangular with diagonal $(\sum_dx_d)^m$. By Jacobi's complementary-minor identity (see, for example, \cite{HJ13}), for
an invertible $q\times q$ matrix $\Gamma$ and $m$-subsets $I,J$,
$\det\bigl((\Gamma^T)^{-1}\bigr)[I,J]=(-1)^{\iota(I)+\iota(J)}\det\Gamma[I^c,J^c]/\det\Gamma$. With
$\theta(I)\theta(J)=(-1)^{\iota(I)+\iota(J)}$ (as $|I|=|J|$, this sign is the same whether the
indices run over $1,\dots,q$ or over $0,\dots,q-1$), over $\F_q(x)$ we get
$B(x)=\det\Gamma(x)\cdot\wedge^m\bigl((\Gamma(x)^T)^{-1}\bigr)$.
Here $\Gamma(x)^T$ is upper triangular in the same basis $(\mathbf b_j)$ as $\Gamma(x)$, by
$T_d^T=T_{-d}$. Its inverse is upper triangular there too. Thus $B(x)$ is upper triangular in $(\mathbf b_R)$ with diagonal
$(\sum_dx_d)^q(\sum_dx_d)^{-m}=(\sum_dx_d)^{q-m}$. Let $Q_0$ be the constant matrix of this change of basis of $W$.
Since $Q_0$ is constant, conjugation by $Q_0$ commutes with taking the coefficient of a monomial:
$Q_0^{-1}\widehat{\mathcal A}_XQ_0=[x^X](Q_0^{-1}A(x)Q_0)$. Therefore, for every $m$-subset $X$,
$\widehat{\mathcal A}_X$ and $\widehat{\mathcal B}_X$ are upper triangular in $(\mathbf b_R)$ with constant diagonals
$[x^X](\sum_dx_d)^m=m!$ and $[x^{X^c}](\sum_dx_d)^{q-m}=(q-m)!$.

\emph{Traces.} The triangular basis on the whole space need not respect $W_0$; we therefore use nilpotence before restricting.
As integers, $K\,m!\,(q-m)!=(q-1)!$. As sums over the $K$ sets $X\in\mathcal C_m$,
$\widehat{\mathcal E}$ and $\widehat{\mathcal F}$ are upper triangular with diagonals $K\,m!$ and $K\,(q-m)!$. Hence
$\widehat{\mathcal E}\widehat{\mathcal F}-K(q-1)!\cdot\mathrm{id}$ is nilpotent.
Both $\widehat{\mathcal E}$ and $\widehat{\mathcal F}$ preserve $W_0$, as shown above, so their product and this
nilpotent difference preserve $W_0$ too. If a power of an operator is zero, the same power of its restriction to an
invariant subspace is zero. Therefore $\mathcal E\mathcal F-K(q-1)!\cdot\mathrm{id}$ is nilpotent on $W_0$, of
dimension $K$, and we get $\mathrm{tr}((\mathcal E\mathcal F)^2)=
K\bigl(K(q-1)!\bigr)^2$. In the basis $(\mathbf b_R\otimes\mathbf b_{R'})$ each $\widehat{\mathcal A}_X\otimes\widehat{\mathcal B}_X$
has entries from $\mathbf b_J\otimes\mathbf b_{J'}$ to $\mathbf b_I\otimes\mathbf b_{I'}$ only if $I\preceq J$ and $I'\preceq J'$, and diagonal
$m!\,(q-m)!$. So $\widehat{\mathcal U}$ has this support and diagonal $(q-1)!$, and so does
$\mathcal S\widehat{\mathcal U}\mathcal S$, as both tensor factors use the same basis. Such operators are closed under
products, with the diagonals multiplying. Thus $(\widehat{\mathcal U}\mathcal S)^2=\widehat{\mathcal U}(\mathcal
S\widehat{\mathcal U}\mathcal S)$ has this support with diagonal $((q-1)!)^2$, and $(\widehat{\mathcal U}\mathcal S)^4-
((q-1)!)^4\cdot\mathrm{id}$ is nilpotent, although $\mathcal S$ itself need not be triangular. Restricting to $W_0\otimes W_0$, of dimension $K^2$:
$\mathrm{tr}((\mathcal U\mathcal S)^4)=K^2((q-1)!)^4$.

\emph{Arithmetic.} First,
$K=\binom{q-1}{m-1}/m\equiv(-1)^{m-1}/m\not\equiv0\pmod q$, since $0<m<q$.
Thus division by $K$ is valid in $\F_q$. Wilson's theorem gives $(q-1)!\equiv-1$, and the integer identity
$K\,m!\,(q-m)!=(q-1)!$ then gives $m!\,(q-m)!\equiv-1/K$. Consequently
$N_{C,m}\equiv K^2=1/m^2$, $\sum_O\Omega(O^c)\equiv K^3$, and by Lemma~\ref{lem:layers},
$N_{B,m}\equiv(q-1)!\,m!\,(q-m)!\,K^3\equiv(-1)(-1/K)K^3=K^2=1/m^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:twoq}]
By Propositions~\ref{prop:rankone} and~\ref{prop:zeval}, $q^2\mid D_{2q}$ and
\[
2N_B-N_C\equiv\sum_{m=1}^{q-1}\frac1{m^2}=\sum_{x\in\F_q^*}x^2\pmod q,
\]
as inversion permutes $\F_q^*$. For $q\ge5$ we pick $y\in\F_q^*$ with $y^2\ne1$. Then
$\sum_xx^2=\sum_x(yx)^2=y^2\sum_xx^2$. So the sum is $0$, and $q^3\mid D_{2q}$. For $q=3$ the sum is $2$. Thus
$D_6/9\equiv1\pmod 3$ and $9\,\|\,D_6$, in agreement with $D_6=2^8\,3^2$ \cite{SW12}.
\end{proof}

\section{Proof of Theorems~\ref{thm:A} and~\ref{thm:B}}\label{sec:cn}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $n\ge8$ be even and $q\le n-2$ a prime. If $q=2$, or $q$ is odd with $q\le n/3$, the natural modulus $M_q(n)$
divides $D_n$ by Theorem~\ref{thm:quadratic}(c). If $n/3<q<n/2$, it does by Theorem~\ref{thm:quad-P}. If $q=n/2$, then
$q\ge5$ and $M_q(n)=q^3$ divides $D_n$ by Theorem~\ref{thm:twoq}. If $n/2<q\le n-2$, then $v_q(n!)=1$ and $q\nmid n$,
so $M_q(n)=q$, and $q\mid D_n$ by Stones and Wanless \cite[Theorem~3.5]{SW12}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $n\ge8$ be even. Every prime factor of $n!\,n$ is at most $n$, and it is not $n$, because $n$ is even and $n>2$.
By \eqref{eq:cn-reduced}, a prime $q$ divides $c_n$ if and only if $M_q(n)$ does not divide $D_n$. If $n-1$ is not prime,
every prime factor of $n!\,n$ is at most $n-2$, and Theorem~\ref{thm:B} shows that $M_q(n)$ divides $D_n$ for each of
them. Hence $n!\,n\mid D_n$ and $c_n=1$. If $p=n-1$ is prime, then $M_p(n)=p$, as $v_p(n!)=1$ and $p\nmid n$. The same argument shows that $n!\,n/p$
divides $D_n$. Therefore
$c_n\mid p$. Drisko's theorem \cite{Dri97} (stated as \cite[Theorem~1.4]{SW12}) gives
$L^e_{p+1}-L^o_{p+1}\equiv(-1)^{(p+1)/2}p^2\pmod{p^3}$. Thus $v_p(\Delta_n)=2$. Since $v_p(n!\,(n-1)!)=2$, we get $p\nmid D_n$ and
$c_n=p$.
\end{proof}

In both cases $n!\,n/(n-1)=n^2(n-2)!$ divides $D_n$, for every even $n\ge8$. Berndsen observed that $(n-2)!$ divides
$D_n$ for even $n\le10$ \cite[p.~20]{Ber12}.

The smaller even orders have $c_2=4$, $c_4=24$ and $c_6=15$, as stated in the introduction. At $n=6$, for
example, $M_2(6)=2^5$ divides $D_6=2^8\,3^2$, but $M_3(6)=3^3$ does not.

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:A} settles the question of Stones and Wanless~\cite{SW12} on congruences modulo divisors of the isotopy-group order $(n!)^3$ for every even $n\ge8$ (and hence for every even $n>2$). Only Drisko's orders, where $n-1$ is prime, yield a nonzero residue modulo a divisor of $(n!)^3$; for every other even $n\ge8$, the full order $(n!)^3$ divides $L^e_n-L^o_n$ and $c_n=1$. Theorem~\ref{thm:C} shows further that for every fixed prime $q$, the $q$-adic valuation $v_q(L^e_n-L^o_n)$ grows at least quadratically in $n$, placing the $q$-part of $D_n$ far beyond the natural modulus $M_q(n)$ accessible to Sylow $q$-subgroup orbit counts.

As Glynn~\cite{Gly10} and Stones and Wanless~\cite[p.~7]{SW12} recorded, Drisko's~\cite{Dri98} argument for orders $n=2^rp$ depends on an unverified lemma of Zappa and remains open. Combined with Theorem~\ref{thm:A}, this means that the smallest open order $n=26$ has $c_{26}=1$ and cannot be resolved by any congruence modulo a divisor of $(26!)^3$.

What lies beyond isotopy-group congruences remains largely unexplored. Glynn~\cite{Gly10} resolved the orders with $n+1$ prime through a congruence modulo $p=n+1$, which does not divide $(n!)^3$; whether congruences modulo larger primes or built from non-isotopy symmetries can reach orders where neither $n-1$ nor $n+1$ is prime, starting at $n=26$, is unknown. Within the $q$-adic picture itself, Theorem~\ref{thm:C} establishes the quadratic lower bound $v_q(L^e_n-L^o_n)\ge v_q(n!\,(n-1)!)+a(a-1)/2$ with $a=\lfloor n/q\rfloor$ (giving $2^{181}\mid D_{26}$ from the exact sum), yet the true asymptotic growth rate and leading constant of $v_q(D_n)$ as $n\to\infty$ are not known. Outside congruences altogether, Alpoge~\cite{Alp17} proved square-root cancellation in the signs of Latin squares, while Kumar and Landsberg~\cite{KL15} and Amanov and Yeliussizov~\cite{AY23} recast the conjecture through $\mathrm{SU}(n)$ integrals and tensor invariants; whether analytic or representation-theoretic tools can establish $L^e_n\ne L^o_n$ directly at $n=26$ and beyond is open.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.


\begin{thebibliography}{99}
\bibitem{AZ18} M.~Aigner and G.~M.~Ziegler, \emph{Proofs from THE BOOK}, 6th ed., Springer, Berlin, 2018.
\bibitem{AT92} N.~Alon and M.~Tarsi, Colorings and orientations of graphs, \emph{Combinatorica} 12 (1992) 125--134.
\bibitem{Alp17} L.~Alpoge, Square-root cancellation for the signs of Latin squares, \emph{Combinatorica} 37 (2017) 137--142.
\bibitem{AY23} A.~Amanov and D.~Yeliussizov, Fundamental invariants of tensors, Latin hypercubes, and rectangular Kronecker coefficients, \emph{Int.\ Math.\ Res.\ Not.\ IMRN} 2023 (2023) 17552--17599.
\bibitem{ABS04} R.~Arratia, B.~Bollob\'as and G.~B.~Sorkin, The interlace polynomial of a graph, \emph{J.\ Combin.\ Theory
Ser.\ B} 92 (2004) 199--233; arXiv:math/0209045 (theorem numbers refer to the arXiv version).
\bibitem{Bab19} C.~Babbage, Demonstration of a theorem relating to prime numbers, \emph{Edinburgh Philos.\ J.} 1 (1819)
46--49.
\bibitem{Ber12} J.~Berndsen, Three problems in algebraic combinatorics, Master's thesis, Eindhoven University of Technology,
2012, \url{https://research.tue.nl/p/en/studenttheses/three-problems-in-algebraic-combinatorics}
\bibitem{Bol02} B.~Bollob\'as, Evaluations of the circuit partition polynomial, \emph{J.\ Combin.\ Theory Ser.\ B} 85 (2002)
261--268.
\bibitem{BI17} P.~B\"urgisser and C.~Ikenmeyer, Fundamental invariants of orbit closures, \emph{J.\ Algebra} 477 (2017) 390--434.
\bibitem{Dri97} A.~A.~Drisko, On the number of even and odd Latin squares of order $p+1$, \emph{Adv.\ Math.} 128 (1997)
20--35.
\bibitem{Dri98} A.~A.~Drisko, Proof of the Alon--Tarsi conjecture for $n=2^rp$, \emph{Electron.\ J.\ Combin.} 5 (1998)
\#R28.
\bibitem{Gal95} F.~Galvin, The list chromatic index of a bipartite multigraph, \emph{J.\ Combin.\ Theory Ser.\ B} 63 (1995)
153--158.
\bibitem{Gly10} D.~G.~Glynn, The conjectures of Alon--Tarsi and Rota in dimension prime minus one, \emph{SIAM J.\ Discrete
Math.} 24 (2010) 394--399.
\bibitem{Hal36} P.~Hall, The Eulerian functions of a group, \emph{Quart.\ J.\ Math.\ Oxford Ser.} 7 (1936) 134--151.
\bibitem{HJ13} R.~A.~Horn and C.~R.~Johnson, \emph{Matrix Analysis}, 2nd ed., Cambridge University Press, Cambridge, 2013.
\bibitem{HR94} R.~Huang and G.-C.~Rota, On the relations of various conjectures on Latin squares and straightening
coefficients, \emph{Discrete Math.} 128 (1994) 225--236.
\bibitem{Jan95} J.~C.~M.~Janssen, On even and odd Latin squares, \emph{J.\ Combin.\ Theory Ser.\ A} 69 (1995) 173--181.
\bibitem{KL15} S.~Kumar and J.~M.~Landsberg, Connections between conjectures of Alon--Tarsi, Hadamard--Howe, and integrals over the special unitary group, \emph{Discrete Math.} 338 (2015) 1232--1238.
\bibitem{LV83} M.~Las~Vergnas, Le polyn\^ome de Martin d'un graphe eul\'erien, \emph{Ann.\ Discrete Math.} 17 (1983)
397--411.
\bibitem{MM13} S.~Mertens and C.~Moore, The complexity of the fermionant and immanants of constant width, \emph{Theory
Comput.} 9 (2013) 273--282.
\bibitem{OPG} Open Problem Garden, Even vs.\ odd latin squares (N.~Alon and M.~Tarsi, 1992), \url{https://www.openproblemgarden.org/op/even_vs_odd_latin_squares}
\bibitem{Poly12} Polymath~12, Rota's basis conjecture (led by T.~Chow, 2017), \url{https://polymathprojects.org/2017/02/23/rotas-basis-conjecture-polymath-12/}
\bibitem{Sau24} L.~Sauermann, Rota's basis conjecture holds for random bases of vector spaces, \emph{European J.\ Combin.} 121 (2024) 103836.
\bibitem{SW12} D.~S.~Stones and I.~M.~Wanless, How not to prove the Alon--Tarsi conjecture, \emph{Nagoya Math.\ J.} 205
(2012) 1--24.
\bibitem{Zol72} G.~Zolotareff, Nouvelle d\'emonstration de la loi de r\'eciprocit\'e de Legendre, \emph{Nouv.\ Ann.\ Math.\
(2)} 11 (1872) 354--362.
\end{thebibliography}
\end{document}